\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{float,booktabs,array,tabularx,multirow,enumitem,needspace,placeins,caption}
\usepackage[table,dvipsnames]{xcolor}
\usepackage{tcolorbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={The Complexity of Fair Division: Private and Public, Goods and Bads},pdfauthor={Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}

\setlist{leftmargin=1.7em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\definecolor{easyfill}{HTML}{D3ECD8}
\definecolor{easyink}{HTML}{1C5E35}
\definecolor{hardfill}{HTML}{F8D2CB}
\definecolor{hardink}{HTML}{94281B}
\definecolor{openfill}{HTML}{E2E4E8}
\definecolor{openink}{HTML}{3F4754}
\definecolor{irrfill}{HTML}{FBE7B2}
\definecolor{irrink}{HTML}{76560A}
\definecolor{agentA}{HTML}{4C78A8}
\definecolor{agentB}{HTML}{E39A3B}
\definecolor{agentC}{HTML}{7F6BB3}
\newcommand{\newmark}{\textsuperscript{$\star$}}
\newcommand{\easy}[1]{\cellcolor{easyfill}\textcolor{easyink}{#1}}
\newcommand{\hard}[1]{\cellcolor{hardfill}\textcolor{hardink}{#1}}
\newcommand{\opn}[1]{\cellcolor{openfill}\textcolor{openink}{#1}}
\newcommand{\irr}[1]{\cellcolor{irrfill}\textcolor{irrink}{#1}}
\newcommand{\key}[2]{{\setlength{\fboxsep}{1.5pt}\colorbox{#1fill}{\textcolor{#1ink}{\strut\,#2\,}}}}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{Y}{>{\centering\arraybackslash}X}
\newcolumntype{C}[1]{>{\centering\arraybackslash}p{#1}}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.2em}{\LARGE\@title\par}\vspace{.7em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.3em}}
\makeatother
\title{The Complexity of Fair Division:\\Private and Public, Goods and Bads}
\author{Nisarg Shah\\University of Toronto}
\begin{document}
\maketitle

\begin{abstract}
How hard is it to compute a fair allocation? We give an overview for additive preferences across four settings, in which resources are private or public and are goods or bads, and across criteria ranging from equilibrium to individual fair shares. For divisible resources and equal entitlements, fairness toward every group can be achieved in strongly polynomial time for private goods, for public goods, and for private chores. Computing an equilibrium for private chores, in contrast, is CLS-complete. For public bads, already computing a core allocation is CLS-complete. For indivisible private items, combining the standard relaxation of envy-freeness with fractional Pareto optimality is strongly polynomial for goods but PPAD-complete for chores. We combine the results of five manuscripts with new results that complete the picture.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} The new results in this overview were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
Several departments share a computing facility. They divide its processor time and its maintenance work among themselves, and jointly decide which upgrades to buy and when to shut the facility down for repairs. These decisions illustrate the four settings of fair division in \Cref{fig:settings}. A resource is \emph{private} if it is divided among the agents, and \emph{public} if one decision affects all of them. It is a \emph{good} if agents derive utility from it, and a \emph{bad} if it imposes costs on them. Private bads are known as \emph{chores}. What does fairness mean in each setting (\Cref{tab:criteria,fig:implications}), and how hard is it to achieve (\Cref{tab:main,tab:int})?

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \px/\py in {0/0,8/0,0/-2.5,8/-2.5}{\draw[black!35,rounded corners=2.5pt] (\px,\py) rectangle ++(7.75,-2.3);}
\node[font=\bfseries] at (3.87,.27) {Goods};
\node[font=\bfseries] at (11.87,.27) {Bads};
\node[font=\bfseries,rotate=90] at (-.3,-1.15) {Private};
\node[font=\bfseries,rotate=90] at (-.3,-3.65) {Public};
\foreach \px/\py/\tt/\ex in {0/0/Private goods/divide processor time,8/0/Private chores/divide maintenance work,0/-2.5/Public goods/split a budget over upgrades,8/-2.5/Public bads/split a shutdown over dates}{
 \node[anchor=base west,inner sep=0pt] at (\px+.2,\py-.45) {\textbf{\tt:} \ex};}
\foreach \px/\itm in {0/item,8/chore}{
 \foreach \row/\a/\b in {1/1.9/3.2,2/.8/2.5}{
  \node[anchor=base west,inner sep=0pt,font=\footnotesize] at (\px+.2,-.53-.42*\row) {\itm\ \row};
  \fill[agentA] (\px+1.35,-.6-.42*\row) rectangle ++(\a,.29);
  \fill[agentB] (\px+1.35+\a,-.6-.42*\row) rectangle ++(\b-\a,.29);
  \fill[agentC] (\px+1.35+\b,-.6-.42*\row) rectangle ++(3.9-\b,.29);}
 \node[anchor=west,inner sep=0pt,font=\footnotesize,align=left] at (\px+5.5,-1.08) {each part goes\\to one agent};
 \foreach \k/\c/\n in {0/agentA/1,1/agentB/2,2/agentC/3}{\fill[\c] (\px+1.4+1.4*\k,-1.9) circle (.09); \node[anchor=west,font=\footnotesize,inner sep=2pt] at (\px+1.5+1.4*\k,-1.9) {agent \n};}}
\foreach \px/\itm in {0/project,8/date}{
 \fill[black!55] (\px+.2,-3.56) rectangle ++(2.05,.36);
 \fill[black!30] (\px+2.25,-3.56) rectangle ++(1.6,.36);
 \fill[black!14] (\px+3.85,-3.56) rectangle ++(1.4,.36);
 \node[font=\footnotesize,text=white] at (\px+1.22,-3.38) {\itm\ 1};
 \node[font=\footnotesize] at (\px+3.05,-3.38) {\itm\ 2};
 \node[font=\footnotesize] at (\px+4.55,-3.38) {\itm\ 3};
 \foreach \k/\c/\n in {0/agentA/1,1/agentB/2,2/agentC/3}{
  \draw[-{Stealth[length=1.5mm]},black!55] (\px+2.72,-3.62)--(\px+1.4+1.4*\k-.02,-4.26);
  \fill[\c] (\px+1.4+1.4*\k,-4.4) circle (.09); \node[anchor=west,font=\footnotesize,inner sep=2pt] at (\px+1.5+1.4*\k,-4.4) {agent \n};}
 \node[anchor=west,inner sep=0pt,font=\footnotesize,align=left] at (\px+5.5,-3.38) {the whole split\\affects everyone};}
\end{tikzpicture}
\caption{The four settings. Agents have additive utilities or costs. For goods, we assume that each agent has a positive value for some good. For public bads, we assume that instances are \emph{axes-cutting}: each agent has an alternative that imposes a positive cost on her alone. This includes private chores as a special case. Without this assumption, the core may be empty.}\label{fig:settings}
\end{figure}

\subsection{What Is Fair?}\label{sec:criteria}
We focus on equal entitlements. Below equilibrium, the criteria form two families. In the first, a group compares itself with others, asking for their bundles if resources are private and for their claims if resources are public. In the second, a group asks only for its own share of the resources. An allocation is \emph{Pareto optimal} (PO) if no other allocation makes some agent better off and none worse off.

\begin{table}[H]
\centering\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}l>{\hsize=.93\hsize}L>{\hsize=1.07\hsize}L@{}}
\toprule
\textbf{Criterion}&\textbf{Private goods and chores}&\textbf{Public goods and bads}\\
\midrule
\textbf{Equilibrium}&\multicolumn{2}{>{\hsize=\dimexpr2\hsize+2\tabcolsep\relax}L}{\emph{Proportional fairness} (PF): switching to any other allocation does not, on average, increase the agents' utilities (or decrease their costs) in percentage terms. This is competitive equilibrium with equal incomes (CEEI) for private resources and Lindahl equilibrium for public ones. For bads, we also require every agent to have a positive cost.}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Comparing with others}}\\
\textbf{Group}&\emph{Group fairness} (GF): no group $S$ prefers to redivide the bundles of any group $T$ among its members, after scaling for the sizes of $S$ and $T$.&\emph{Group harm ratio} (1-GHR): if a group $D$ gives up its claim, no group $S$ can use it to improve on $(|S|+|D|)/|S|$ times its current utilities or costs without harming the remaining agents.\\
\textbf{Equal-sized}&\emph{Group envy-freeness} (GEF): $|S|=|T|$.&1-EGHR: $|D|\le|S|$.\\
\textbf{Individual}&\emph{Envy-freeness} (EF): $|S|=|T|=1$.&1-IHR: $|S|=|D|=1$.\\
\midrule
\multicolumn{3}{@{}l}{\emph{Claiming one's own share}}\\
\textbf{Core}&No group $S$ can improve by dividing an $|S|/n$ fraction of every item among its members.&Goods: no group $S$ can improve by spending an $|S|/n$ fraction of the budget. Bads: the bounded-externality (BE) core, where the bar for $S$ rises with the cost it imposes on others.\\
\textbf{Fair share}&Each agent receives at least $1/n$ of her utility for all goods, or at most $1/n$ of her cost for all chores.&Each agent receives at least $1/n$ of her utility for her best project, or at most $1/n$ of her least cost for an alternative that affects only her.\\
\bottomrule
\end{tabularx}
\caption{The fairness criteria for $n$ agents with equal entitlements. The equal-sized and individual criteria restrict the group sizes. A group improves (on given benchmarks) if some member is better off and none is worse off. For bads, $D$ must bear no cost after giving up its claim. See \Cref{sec:model} for formal definitions.}\label{tab:criteria}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=.95cm,
 crit/.style={rounded corners=2pt,inner xsep=4.5pt,inner ysep=3pt,font=\footnotesize,minimum height=.5cm},
 e/.style={crit,fill=easyfill,text=easyink},h/.style={crit,fill=hardfill,text=hardink},
 o/.style={crit,fill=openfill,text=openink},r/.style={crit,fill=irrfill,text=irrink},
 imp/.style={-{Stealth[length=1.5mm]},semithick,draw=black!60}]
\newcommand{\lattice}[9]{
 \begin{scope}[shift={(#1,#2)}]
  \node[font=\small\bfseries] at (0,.62) {\strut #3};
  \node[#4] (pf) at (0,0) {Equilibrium};
  \node[#5] (g) at (-.85,-.95) {#6};
  \node[#5] (eg) at (-1.1,-1.9) {#7};
  \node[#8] (ind) at (-1.1,-2.85) {#9};
  \node[e] (fs) at (.95,-2.85) {Fair share};
  \draw[imp] (pf)--(g); \draw[imp] (g)--(eg); \draw[imp] (eg)--(ind);
 \end{scope}}
\lattice{0}{0}{Private goods}{e}{e}{GF}{GEF}{e}{EF}
\node[e] (core) at (.95,-1.9) {Core}; \draw[imp] (g)--(core); \draw[imp] (core)--(fs); \draw[imp] (ind)--(fs);
\lattice{4.1}{0}{Public goods}{r}{e}{1-GHR}{1-EGHR}{e}{1-IHR}
\node[e] (core) at (5.05,-1.9) {Core}; \draw[imp] (g)--(core); \draw[imp] (core)--(fs);
\lattice{8.2}{0}{Private chores}{h}{e}{GF}{GEF}{e}{EF}
\node[e] (core) at (9.15,-1.9) {Core}; \draw[imp] (g)--(core); \draw[imp] (core)--(fs); \draw[imp] (ind)--(fs);
\lattice{12.4}{0}{Public bads}{h}{h}{1-GHR}{1-EGHR}{o}{1-IHR}
\node[h] (core) at (13.3,-.95) {BE core}; \node[h] (ze) at (13.4,-1.9) {Zero-ext.\ core};
\draw[imp] (pf)--(core); \draw[imp] (core)--(ze); \draw[imp] (g)--(ze); \draw[imp] (ze.south-|fs.north)--(fs.north);
\end{tikzpicture}

\smallskip
{\footnotesize Computing a rational allocation:\enspace\key{easy}{strongly polynomial}\enspace\key{hard}{PLS- or CLS-complete}\enspace\key{open}{open}\enspace\key{irr}{may not exist (irrational)}}
\caption{Implications between the criteria for divisible resources and equal entitlements. All criteria above the bottom row imply PO, and the colors of the bottom row refer to achieving the criterion together with PO. The zero-externality core is the relaxation of the BE core in which a group may not impose any cost on others. For private chores, it is exactly the core.}\label{fig:implications}
\end{figure}

\subsection{How Hard Is It to Be Fair?}\label{sec:landscape}
\Cref{tab:main} answers this question for divisible resources and \Cref{tab:int} for indivisible ones.

\begin{table}[H]
\centering\small
\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.2}
\setlength{\arrayrulewidth}{.9pt}\arrayrulecolor{white}
\newcommand{\sm}[1]{\textcolor{black!42}{#1}}
\newcommand{\SP}{\easy{Strongly poly.}}
\newcommand{\SPn}{\easy{Strongly poly.\newmark}}
\newcommand{\hd}[2]{\multicolumn{#1}{c}{#2}}
\begin{tabular}{@{}l@{\hspace{4pt}}>{\footnotesize}C{2.05cm}|>{\footnotesize}C{2.12cm}|>{\footnotesize}C{2.12cm}|>{\footnotesize}C{2.26cm}@{\hspace{3pt}}>{\footnotesize}C{.86cm}|>{\footnotesize}C{.86cm}|>{\footnotesize}C{.86cm}|>{\footnotesize}C{.86cm}@{}}
\arrayrulecolor{black}\specialrule{.08em}{0pt}{2pt}\arrayrulecolor{white}
&\hd{4}{\textbf{Equal entitlements}}&\hd{4}{\textbf{Arbitrary entitlements}}\\
&\hd{2}{Goods}&\hd{2}{Bads}&\hd{2}{Goods}&\hd{2}{Bads}\\
\textbf{Criterion}&\hd{1}{Private}&\hd{1}{Public}&\hd{1}{Private}&\hd{1}{Public}&\hd{1}{\footnotesize Private}&\hd{1}{\footnotesize Public}&\hd{1}{\footnotesize Private}&\hd{1}{\footnotesize Public}\\
\arrayrulecolor{black}\specialrule{.05em}{1pt}{2pt}\arrayrulecolor{white}
Equilibrium&\SP&\irr{Irrational}&\hard{CLS-complete}&\hard{PLS-complete}&\sm{SP}&\sm{irr.}&\sm{CLS}&\sm{PLS}\\\hline
Group&\SP&\SPn&\SPn&\hard{CLS-complete\newmark}&\sm{SP}&\easy{P\newmark}&\hard{CLS\newmark}&\sm{CLS}\\\hline
Equal-sized group&\SP&\SPn&\SPn&\hard{CLS-complete\newmark}&\sm{SP}&\easy{P\newmark}&\hard{CLS\newmark}&\sm{CLS}\\\hline
Individual + PO&\SP&\SPn&\SP&\opn{Open}&\sm{SP}&\easy{P\newmark}&\hard{CLS}&\sm{open}\\\hline
Core&\SP&\SP&\SP&\hard{CLS-complete}&\sm{SP}&\sm{SP}&\hard{CLS}&\sm{CLS}\\\hline
Fair share + PO&\SP&\SP&\SP&\SP&\sm{SP}&\sm{SP}&\sm{SP}&\sm{SP}\\
\arrayrulecolor{black}\specialrule{.05em}{2pt}{1pt}\arrayrulecolor{white}
Main source&\citep{Orl10}&\citep{PG}&\citep{DC}&\citep{PB}&\multicolumn{4}{c}{\footnotesize\citep{DC,LMTYZ26,KMN26}}\\
\arrayrulecolor{black}\specialrule{.08em}{1pt}{0pt}
\end{tabular}
\caption{Computing a rational fair allocation of divisible resources. \emph{Irrational}: the only solution can be irrational. SP and P stand for strongly polynomial and polynomial time, and CLS and PLS for completeness. On the right, only entries that differ from the left are colored. A star marks new results of this overview.}\label{tab:main}
\end{table}

\begin{itemize}[leftmargin=1.2em,topsep=2pt,itemsep=2pt,parsep=0pt]
\item \textbf{Goods are easy.} For private goods, one can compute an equilibrium, which satisfies every criterion. For public goods, the only equilibrium can be irrational~\citep{AACKLP23,KP26}, but one can compute a rational allocation satisfying all the other criteria simultaneously.
\item \textbf{Private chores are easy, except for equilibrium.} Computing an equilibrium is CLS-complete, but one can compute an allocation satisfying all the other criteria in \Cref{tab:main} simultaneously in strongly polynomial time.
\item \textbf{Public bads are hard.} Even without equilibrium, protecting groups is CLS-complete, and externalities are not the reason, since this holds even for the zero-externality core. Without the axes-cutting assumption, one can still efficiently achieve the \emph{completion core}, in which a group assumes the worst about the part of the decision it does not control~\citep{CEPS26,PB}.
\item \textbf{Arbitrary entitlements matter most for private chores.} There, the two group criteria, EF with PO, and the core all become CLS-complete. No criterion for goods becomes hard.
\item \textbf{Indivisibility separates goods from chores.} \emph{Envy-freeness up to one item} (EF1) and \emph{fractional PO} (fPO), which excludes even fractional improvements, are easy to achieve together for goods, but PPAD-complete for chores (\Cref{tab:int}). Public resources are less understood.
\item \textbf{Verifying can be harder than computing.} Verifying core membership is strongly coNP-complete for public goods, private chores and public bads (\Cref{sec:check}).
\end{itemize}

\begin{table}[H]
\centering\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\setlength{\arrayrulewidth}{.9pt}\arrayrulecolor{white}
\begin{tabular}{@{}l@{\hspace{10pt}}C{3.9cm}|C{4.2cm}}
\arrayrulecolor{black}\specialrule{.08em}{0pt}{2pt}\arrayrulecolor{white}
\textbf{Criterion}&\multicolumn{1}{c}{Private goods}&\multicolumn{1}{c}{Private chores}\\
\arrayrulecolor{black}\specialrule{.05em}{1pt}{2pt}\arrayrulecolor{white}
EF1 and fPO&\easy{Strongly poly.~\citep{IG}}&\hard{PPAD-complete~\citep{IC}}\\\hline
EF1 and PO&\easy{Strongly poly.~\citep{IG}}&\opn{Open}\\\hline
Core up to one item and fPO&\easy{Strongly poly.\newmark}&\easy{Strongly poly.\newmark}\\\hline
Proportionality up to one item and fPO&\easy{Strongly poly.~\citep{AMS}}&\easy{Strongly poly.~\citep{AMS}}\\
\arrayrulecolor{black}\specialrule{.08em}{2pt}{0pt}
\end{tabular}
\caption{Computing a fair allocation of indivisible private items for equal entitlements. In the core up to one item, agents evaluate their own bundles after adding one good or removing one chore. We assume that each agent values some good.}\label{tab:int}
\end{table}

\subsection{Sources and New Results}\label{sec:sources}
\paragraph{Sources.}
The classical market algorithm of \citet{Orl10} covers divisible private goods. The rest of the picture is based on five manuscripts, one for each remaining setting with divisible resources and one each for indivisible goods and chores.
\begin{itemize}[nosep]
\item \emph{Public goods.} \citet{PG} compute a rational core allocation in strongly polynomial time for arbitrary entitlements, together with approximate proportional fairness, and show that verifying core membership is strongly coNP-complete.
\item \emph{Public bads.} \citet{PB} classify the two cores introduced by \citet{CEPS26}, the BE core and the completion core, and strictly positive PF, for which PLS-completeness holds even if the allocation may use algebraic probabilities.
\item \emph{Private chores.} \citet{DC} computes an allocation that is EF, PO and in the core in strongly polynomial time, proves that computing an equilibrium is CLS-complete, treats mixed manna, and proves hardness for arbitrary entitlements and for verification.
\item \emph{Indivisible private goods.} \citet{IG} compute an EF1 and fPO allocation in strongly polynomial time.
\item \emph{Indivisible private chores.} \citet{IC} proves that computing an EF1 and fPO allocation is PPAD-complete, and studies approximation, mixed manna and goods with copies.
\end{itemize}

\paragraph{New results.}
These manuscripts study different criteria. The common starting point is to compare decisions across applications through the agents' preferences~\citep{NS}. To compare the settings, we extend their results to a common list. For private chores, we show that the allocation of \citet{DC} satisfies group fairness (\Cref{thm:ch}). For public goods, we extend the algorithm of \citet{PG} to the group harm ratio (\Cref{thm:good}), which answers a computational question of \citet{EFS}. For public bads, we show that the hardness proof of \citet{PB} applies to group and equal-sized group harm ratios (\Cref{thm:bad}). For arbitrary entitlements, we derive the hardness of the group criteria for private chores (\Cref{cor:w}). We also prove that verifying the group criteria is hard (\Cref{thm:verify}), apply the rounding technique of \citet{AMS} to core allocations to obtain the core up to one item (\Cref{thm:round}), and study how close the criteria are to equilibrium (\Cref{thm:rep,thm:be}).

\paragraph{Conventions.}
All inputs are rational and encoded in binary, and public alternatives are listed explicitly. By \emph{strongly polynomial time} we mean a number of arithmetic operations and comparisons polynomial in the numbers of agents and of items or alternatives, on numbers of bit length polynomial in the input length. As verifying some of the criteria is hard, we follow \citet{ABFSTZ26} and define PLS, CLS and PPAD as the classes of total search problems that reduce in polynomial time to their canonical complete problems, without requiring that solutions be verifiable in polynomial time (\Cref{sec:check}). Completeness is under the same reductions. When we allow algebraic probabilities, each of them is given by an integer polynomial, whose coefficients are all listed, and an interval that isolates one of its roots.

\section{Model and Fairness Criteria}\label{sec:model}
This section defines the four settings and the criteria of \Cref{tab:criteria} formally, for arbitrary entitlements.

\subsection{Settings}\label{sec:settings}
There is a set $N=[n]$ of agents. Agent $i$ has a positive rational entitlement $B_i$, and we set $b_i=B_i/\sum_k B_k$ and $b(S)=\sum_{i\in S}b_i$ for $S\subseteq N$, with $b_i=1/n$ for equal entitlements. Agents have nonnegative utilities for goods and nonnegative costs for bads. We write $v_{ig}$ for the utility and $c_{ig}$ for the cost of agent $i$ for an item or alternative $g$, and $a_{ig}$ for either of them in statements that cover both. An allocation gives every agent $i$ a utility or cost $z_i$, and we call $z=(z_i)_{i\in N}$ its \emph{profile}. Agents prefer larger values of $z_i$ for goods and smaller ones for bads. Given a benchmark for each member of a coalition, a \emph{Pareto improvement} on the benchmarks makes every member at least as well off as her benchmark and some member strictly better off.

\paragraph{Private resources.}
There are $m$ divisible items, each of unit supply. An allocation $x$ gives agent $i$ a bundle $x_i\in\R_{\ge0}^m$, where $\sum_{i\in N} x_i=\one$, and $z_i=a_i(x_i)$ for the linear function $a_i(y)=\sum_g a_{ig}y_g$. For goods, we assume that each agent has a positive value for some good. For chores, we may give every chore for which some agent has zero cost to such an agent and remove it from the instance, which preserves the group criteria, the core, proportionality and PO (\Cref{app:edges}). Unless stated otherwise, we therefore assume that all costs are positive and that at least one chore remains.

\paragraph{Public resources.}
There are $m$ alternatives, which are listed explicitly. An allocation $x$ divides one unit among them, and $z_i=\sum_g a_{ig}x_g$. We write $a^g\in\R_{\ge0}^n$ for the vector with entries $a_{ig}$. For public goods, the alternatives are projects, $x_g$ is the fraction of the total budget spent on project $g$, there are no funding caps, and each agent has a positive value for some project. For public bads, we follow \citet{CEPS26} and assume that every alternative imposes a positive cost on some agent and that every agent has at least two distinct costs. An \emph{axis} of agent $i$ is an alternative that imposes a positive cost on $i$ and zero cost on every other agent. An instance is \emph{axes-cutting} if every agent has an axis~\citep{MV05}. We assume this for public bads throughout, except where we consider the completion core on general instances.

\paragraph{Feasible profiles.}
Let $Z$ be the set of profiles of all allocations. Writing $e_i$ for the $i$th unit vector, we have
\[
 Z=\sum_{g=1}^m\conv\{a_{1g}e_1,\ldots,a_{ng}e_n\}\ \text{ (private)}\qquad\text{and}\qquad
 Z=\conv\{a^1,\ldots,a^m\}\ \text{ (public)},
\]
where the first sum is a Minkowski sum. For $n\ge2$, private resources can be modeled as public ones by treating every assignment of whole items to agents as an alternative. This does not change $Z$, since assigning each item $g$ independently to agent $i$ with probability $x_{ig}$ gives the same expected profile as the fractional allocation $x$. It can, however, require $n^m$ alternatives. Conversely, an arbitrary list of alternatives need not arise from private items. In particular, hardness results for public bads do not apply to private chores.

\subsection{Criteria for Private Resources}\label{sec:gf}
How well could a coalition $S$ do if it took over the bundles of a coalition $T$? For divisible items and equal entitlements, group fairness and group envy-freeness are classical, and \citet{Tho11} gives an overview. \citet{CFVS} study group fairness for indivisible goods. We measure the size of a coalition by its entitlement.

\begin{definition}[Group fairness]\label{def:gf}
An allocation $x$ with profile $z$ is \emph{group fair} (GF) if there are no nonempty coalitions $S,T\subseteq N$, which may overlap, such that $\sum_{j\in T}x_j$ can be divided completely among the members of $S$ in a way that is a Pareto improvement on the benchmarks
\[
                 \frac{b(T)}{b(S)}\,z_i\qquad(i\in S).
\]
It is \emph{group envy-free} (GEF) if this holds for all $S,T$ with $|S|=|T|$, and \emph{envy-free} (EF) if it holds for all $S,T$ with $|S|=|T|=1$.
\end{definition}

Thus EF compares $a_i(x_i)/b_i$ with $a_i(x_j)/b_j$. For arbitrary entitlements, GEF still restricts the numbers of agents in $S$ and $T$. \Cref{app:mass} discusses the variant that requires $b(S)=b(T)$ instead.

GF implies the other criteria for private resources through particular choices of $T$.
\begin{itemize}
\item For $T=N$, we obtain the \emph{core}. Since the functions $a_i$ are linear, we may scale by $b(S)$. Hence an allocation is in the core if no coalition $S$ can obtain a Pareto improvement on $(z_i)_{i\in S}$ by dividing a $b(S)$ fraction of every item among its members.
\item For $T=N$ and $S=\{i\}$, we obtain \emph{proportionality}, that is, $z_i\ge b_iv_i(\one)$ for goods and $z_i\le b_ic_i(\one)$ for chores.
\item For $S=T=N$, we obtain PO.
\end{itemize}
Proportionality also follows from EF. Multiplying the inequality for agents $i$ and $j$ by $b_ib_j$ and summing over all $j$ compares $z_i$ with $b_i a_i(\one)$.

\subsection{Criteria for Public Resources}\label{sec:ghr}
With public resources, agents do not own bundles that others could take over. Instead, suppose that the agents in $D$ give up their claims in favor of the agents in $S$. The \emph{harm ratio} of \citet{EFS} asks how much $S$ can then gain if all remaining agents, the \emph{bystanders}, must not be harmed. We use the extension to arbitrary entitlements that \citet{EFS} discuss for goods, and introduce its counterpart for bads.

\begin{definition}[Group harm ratio at one]\label{def:ghr}
For disjoint coalitions $S,D\subseteq N$ with $S\ne\varnothing$, let
\[
           r=\frac{b(S)+b(D)}{b(S)}=1+\frac{b(D)}{b(S)}.
\]
An allocation with profile $z$ satisfies \emph{1-GHR} if there are no such $S,D$ and no $y\in Z$ that satisfies the following inequalities, at least one of them strictly for a member of $S$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $i\in S$ & $i\in D$ & $i\notin S\cup D$\\
\midrule
Public goods & $y_i\ge r z_i$ & $y_i\ge0$ & $y_i\ge z_i$\\
Public bads & $y_i\le r z_i$ & $y_i=0$ & $y_i\le z_i$\\
\bottomrule
\end{tabular}
\end{center}
It satisfies \emph{1-EGHR} if this holds for all $S,D$ with $|D|\le|S|$, and \emph{1-IHR} if it holds for all $S,D$ with $|S|=|D|=1$.
\end{definition}

For example, let entitlements be equal, $S=\{i\}$ and $D=\{j\}$. For goods, 1-IHR is violated if agent $i$ can more than double her utility without harming any agent other than $j$. For bads, it is violated if agent $i$ can relieve agent $j$ of all cost and bear less than twice her current cost, without harming any other agent.

The condition $y_i=0$ for bads reflects that a claim to a bad is a responsibility. If agents in $D$ could bear cost after they are released, $S$ could shift its own cost onto them. In the original definition of \citet{EFS} for equal entitlements, $S$ takes the place of a coalition $T$ that may overlap with $S$, which corresponds to $D=T\setminus S$. A coalition $T$ with $|T|=|S|$ and $T\setminus S=D$ exists exactly if $|D|\le|S|$, since we can add $|S|-|D|$ members of $S$ to $D$. This explains the definition of 1-EGHR.

For $D=\varnothing$ and $S=N$, we obtain PO. For $D=N\setminus S$, we have $r=1/b(S)$ and there are no bystanders. The resulting criteria are as follows.
\begin{itemize}
\item \emph{Public goods.} Scaling by $b(S)$, we obtain the \emph{core}. No coalition $S$ can obtain a Pareto improvement on $(z_i)_{i\in S}$ by spending its share $b(S)$ of the budget. A single agent obtains \emph{individual fair share} (IFS), that is, $z_i\ge b_i\max_g v_{ig}$.
\item \emph{Public bads.} We obtain the \emph{zero-externality core}. No coalition $S$ can obtain a Pareto improvement on $(z_i/b(S))_{i\in S}$ through an allocation that imposes no cost on agents outside $S$. For a single agent, this gives $z_i\le b_i\ell_i$, where $\ell_i$ is the least cost of agent $i$ for an axis of hers. This is the fair share criterion for public bads in \Cref{tab:main}. For equal entitlements, it implies $z_i\le\frac1n\max_g c_{ig}$, which \citet{CEPS26} call strong proportionality.
\end{itemize}
If private chores with positive costs are modeled as public bads, an allocation imposes no cost outside $S$ exactly if it assigns every chore within $S$. In this case, the zero-externality core is the core for private chores.

\paragraph{1-IHR does not imply fair share.}
For private resources, EF implies proportionality. The analogous implication fails for public resources, even together with PO. Consider three agents with equal entitlements and two projects with utility vectors $(1,1,1)$ and $(4,0,0)$. Funding only the first project is PO and satisfies 1-IHR, since every other allocation harms both agents $2$ and $3$. However, the individual fair share of agent $1$ is $4/3$.

\subsection{Cores for Public Bads}\label{sec:baselines}
\citet{CEPS26} introduce two notions of the core for public bads, which \citet{PB} extend to arbitrary entitlements.

\begin{definition}[Cores for public bads]\label{def:cores}
An allocation with profile $z$ is in the \emph{bounded-externality core} (BE core) if there are no nonempty coalition $S\subseteq N$, $\alpha\ge0$ and $y\in Z$ such that
\[
 y_i\le\frac{1-(1-b(S))\alpha}{b(S)}\,z_i\quad(i\in S)
 \qquad\text{and}\qquad y_i\le\alpha z_i\quad(i\notin S),
\]
with a strict inequality for some $i\in S$. Let $c_i^{\max}=\max_g c_{ig}$. The allocation is in the \emph{completion core} if there are no nonempty coalition $S\subseteq N$ and $y\in Z$ such that
\[
                  b(S)y_i+(1-b(S))c_i^{\max}\le z_i\quad(i\in S),
\]
with a strict inequality for some $i\in S$.
\end{definition}

In the BE core, the parameter $\alpha$ bounds the cost that $S$ imposes on others relative to their current costs, and $\alpha=0$ gives the zero-externality core. In the completion core, $S$ controls a $b(S)$ fraction of the decision, and each member assumes that the remaining fraction is allocated in the worst way for her. Substituting the \emph{savings} $c_i^{\max}-c_{ig}$ for utilities turns the completion core into the core for public goods.

\paragraph{The counterpart of the core.}
We treat axes-cutting instances as the counterpart of the other three settings, and the BE core as the counterpart of their core. The BE core lies between PF and the zero-externality core. For private chores modeled as public bads, the zero-externality core is the core, whereas the BE core can be smaller. In fact, computing an allocation of private chores in the BE core is equivalent to computing an equilibrium when entitlements are equal (\Cref{thm:be}). For public bads, computing an allocation in either of them is CLS-complete, so the entry in \Cref{tab:main} does not depend on this choice.

\paragraph{The completion core.}
On axes-cutting instances with equal entitlements, every allocation in the zero-externality core is in the completion core~\citep{PB}. Indeed, the fair share bound gives $z_i\le\ell_i/n\le c_i^{\max}/n$. For a proper coalition $S$, we have $1-b(S)\ge1/n$, so no inequality in the definition of the completion core can be strict. The grand coalition does not block because the allocation is PO. On general instances, the completion core is always nonempty, whereas the BE core can be empty~\citep{CEPS26}.

This inclusion requires equal entitlements. Consider two agents with entitlements $(9/10,1/10)$ and two axes with cost vectors $(1,0)$ and $(0,1)$. Choosing the axes with probabilities $9/10$ and $1/10$ gives the profile $z=(9/10,1/10)$, which is PF and hence in the BE core, since $\sum_ib_iy_i/z_i=y_1+y_2=1$ for every $y\in Z$. It is not in the completion core, since agent $1$ can devote her $9/10$ share of the decision to the second axis and then has cost at most $1/10$. By the same argument for each agent, the only profile in the completion core is $(1/10,9/10)$.

\section{Equilibrium and the Group Criteria}\label{sec:equil}
This section relates the group criteria to equilibrium. Equilibrium implies all of them (\Cref{sec:pf}), but the converse fails. For private resources and equal entitlements, the converse holds if the criteria are satisfied in every replica of the instance (\Cref{sec:replica}). We then explain how one can guarantee the group criteria without computing an equilibrium (\Cref{sec:cert}).

\subsection{Proportional Fairness}\label{sec:pf}
An allocation with profile $z>0$ is \emph{proportionally fair} (PF) if
\begin{equation}\label{eq:pf}
 \sum_{i\in N} b_i\frac{y_i}{z_i}\le1\quad\text{for goods},\qquad
 \sum_{i\in N} b_i\frac{y_i}{z_i}\ge1\quad\text{for bads},
 \qquad\text{for every }y\in Z.
\end{equation}
\citet{CEPS26} extend PF for public bads to profiles with zero costs. Under their definition, choosing an axis of a single agent can be PF, so we require $z>0$ throughout.

Consider the function $\sum_ib_i\log z_i$ over $Z$. For goods, \Cref{eq:pf} is the first-order condition for maximizing it. Since the function is strictly concave, the condition is sufficient, and the profile of a PF allocation is unique. For bads, \Cref{eq:pf} is the first-order condition for \emph{minimizing} the same concave function. This condition can hold at many profiles, and the products $\prod_iz_i^{b_i}$ at these profiles can differ greatly. For private chores and equal entitlements, maximizing the product of costs over the Pareto frontier gives one such profile~\citep{BMSY17}.

We call $w_i=b_i/z_i$ the \emph{weight} of agent $i$. Then $w^\top z=1$, and PF states that $z$ maximizes the weighted utility $w^\top y$ over $y\in Z$ for goods and minimizes the weighted cost for bads.

\paragraph{Private resources.}
For private resources, we set aside goods without value for any agent, which can be assigned arbitrarily at price zero. The prices
\begin{equation}\label{eq:price}
 p_g=\max_{i\in N} w_i v_{ig}\quad\text{for goods},\qquad
 p_g=\min_{i\in N} w_i c_{ig}\quad\text{for chores}
\end{equation}
certify PF. The maximum weighted utility, or the minimum weighted cost, over all allocations is $\sum_gp_g$. Hence an allocation is PF if and only if it gives each item $g$ only to agents $i$ with $w_ia_{ig}=p_g$. The bundle of agent $i$ then has price $p^\top x_i=w_iz_i=b_i$. For goods, $x_i$ maximizes the utility of agent $i$ among bundles of price at most $b_i$. For chores, it minimizes her cost among bundles of price at least $b_i$. Thus PF allocations are competitive equilibrium allocations. The converse also holds. In a competitive equilibrium, each agent receives only items with the best ratio of utility or cost to price, and scaling the prices so that they sum to one gives \Cref{eq:price}. For equal entitlements, this is a \emph{competitive equilibrium with equal incomes} (CEEI).

\paragraph{Public resources.}
For public resources, agent $i$ has the personalized price $w_ia_{ig}$ for alternative $g$. The value of the allocation at her prices is $w_iz_i=b_i$. The personalized prices for each alternative sum to at most one for goods and at least one for bads, with equality for the alternatives used by the allocation. For public goods, these are the prices of a Lindahl equilibrium~\citep{KP26}. For public bads and equal entitlements, they are the prices of a zero-respecting Lindahl equilibrium~\citep{CEPS26}.

\paragraph{Equilibrium implies the group criteria.}
For equal entitlements, the following implications are known. The one for GF is due to \citet{CFVS} for private goods, and \citet{FSV} give a formal proof and extend it to chores. The one for 1-GHR and public goods is due to \citet{EFS}, and the one for the BE core to \citet{CEPS26}.

\begin{proposition}[Equilibrium implies the group criteria]\label{prop:impl}
For arbitrary entitlements, PF implies GF for private resources and 1-GHR for public resources. For public bads, it also implies the BE core.
\end{proposition}
\begin{proof}
In each case, we compare weighted sums under the weights $w_i=b_i/z_i$. For private resources, let $S,T$ be nonempty coalitions and consider a division of $\sum_{j\in T}x_j$ among the members of $S$. The price of the divided items is $\sum_{j\in T}p^\top x_j=b(T)$. By \Cref{eq:price}, the weighted utilities of the members of $S$ sum to at most $b(T)$ for goods, and their weighted costs to at least $b(T)$ for chores. The benchmarks in \Cref{def:gf} have the weighted sum $\frac{b(T)}{b(S)}\sum_{i\in S}w_iz_i=b(T)$. Since all weights are positive, a Pareto improvement on them is impossible.

For public resources, the bounds on $y$ in \Cref{def:ghr} have the weighted sum $r\,b(S)+1-b(S)-b(D)=1$, and those in the definition of the BE core have the weighted sum $1-(1-b(S))\alpha+(1-b(S))\alpha=1$. A vector $y\in Z$ that satisfies all of these bounds, one of them strictly, would violate \Cref{eq:pf}.
\end{proof}

\begin{example}[A group-fair allocation that is not an equilibrium allocation]\label{ex:gf}
Consider two agents with equal entitlements, two private chores, and the following costs and allocation.
\begin{center}
\begin{tabular}{@{}lcc@{\hspace{2em}}cc@{\hspace{2em}}c@{}}
\toprule
 & \multicolumn{2}{c@{\hspace{2em}}}{Costs} & \multicolumn{2}{c@{\hspace{2em}}}{Allocation} & \\
 & Chore 1 & Chore 2 & Chore 1 & Chore 2 & Own cost\\
\midrule
Agent 1 & $1$ & $2$ & $1$ & $1/8$ & $5/4$\\
Agent 2 & $2$ & $1$ & $0$ & $7/8$ & $7/8$\\
\bottomrule
\end{tabular}
\end{center}
The allocation is EF, since agent 1 has cost $7/4$ for the bundle of agent 2, and agent 2 has cost $17/8$ for the bundle of agent 1. Each agent also has less than half of her total cost of $3$. The allocation minimizes the weighted sum of costs for the weights $(1,2)$, so it is PO. It remains to consider $S=\{1,2\}$ and $|T|=1$, where the benchmarks are $5/8$ and $7/16$. For $T=\{1\}$, the bundle contains $9/8$ units of chores. Since each unit costs at least one, the costs sum to at least $9/8$, whereas the benchmarks sum to $17/16$. For $T=\{2\}$ and the weights $(1,2)$, each unit of the second chore has weighted cost at least two, so the weighted costs sum to at least $7/4$, whereas the weighted benchmarks sum to $3/2$. Hence the allocation is group fair.

It is not a CEEI allocation. Agent 1 performs both chores, so in an equilibrium both must have the same ratio of cost to price for her, and the second chore must have twice the price of the first. The prices of the two bundles are then in the ratio $5:7$ and not equal. The same allocation is an equilibrium allocation for the entitlements $5/12$ and $7/12$.
\end{example}

\subsection{Replication}\label{sec:replica}
The example shows that protecting all coalitions of a given population does not require an equilibrium. This changes if we replicate the population. For a positive integer $k$, the \emph{$k$-fold replica} of an instance with private resources has $k$ copies of every agent and a supply of $k$ units of every item. The \emph{$k$-fold replica} of an allocation gives every copy of an agent the bundle of that agent.

\begin{theorem}[Replication]\label{thm:rep}
Consider an allocation of private goods or chores in which every agent has a positive utility or cost, and let entitlements be equal. The following statements are equivalent.
\begin{enumerate}[label=(\roman*),nosep]
\item The allocation is a CEEI allocation.
\item Its $k$-fold replica satisfies GF for every $k$.
\item Its $k$-fold replica satisfies GEF for every $k$.
\item Its $k$-fold replica is in the core for every $k$.
\end{enumerate}
\end{theorem}

The proof in \Cref{app:rep1} shows that it even suffices to consider powers of two for $k$. The theorem has classical antecedents. Under different assumptions on preferences, \citet{DS63} show that the core shrinks to the set of competitive allocations under replication, and \citet{Var74} proves a similar result for fairness toward coalitions. For additive valuations over goods, \citet{FSV} prove that every rule that satisfies GF and is invariant under replication returns only CEEI allocations. \Cref{thm:rep} shows that GEF or the core alone suffices, and that the same holds for chores.

\begin{corollary}[Private chores under replication]\label{cor:rep-chores}
For private chores with equal entitlements, computing an allocation whose $k$-fold replica satisfies GF for every $k$ is CLS-complete. The same holds for GEF and for the core.
\end{corollary}
\begin{proof}
We show that the solutions are exactly the CEEI allocations of the given instance. The claim then follows from the CLS-completeness of computing a CEEI allocation~\citep{DC}. By \Cref{thm:rep}, it suffices to show that every agent has a positive cost in an allocation that satisfies one of the criteria for $k=1$. Recall that all costs are positive and that there is at least one chore. GF and GEF imply EF, so no agent can have an empty bundle while another agent has a positive cost. For the core, suppose that the set $S$ of agents with positive costs is a proper coalition. These agents perform all chores, so by taking the bundles $b(S)x_i$ for $i\in S$, the coalition performs its share of every chore at a strictly lower cost for every member.
\end{proof}

By the proof of \Cref{thm:rep}, the corollary also holds if the criterion is required only for powers of two.

\paragraph{Public resources.}
For public resources, copying agents does not have this effect. If a coalition for public goods contains one copy of an agent, adding her other copies increases its share of the budget without adding a new requirement. Replication therefore adds no constraints to the core. One can instead let agents participate fractionally, as in the fractional version of group fairness of \citet{FSV} for private goods.

\begin{proposition}[Fractional participation]\label{prop:frac}
An allocation with profile $z>0$ is PF if and only if there are no nonzero $\alpha\in[0,1]^n$ and $y\in Z$ such that every agent $i$ weakly prefers $(b^\top\alpha)\,y_i$ to $\alpha_iz_i$, and some agent $i$ with $\alpha_i>0$ strictly prefers it.
\end{proposition}
\begin{proof}
We give the proof for goods. The proof for bads reverses all inequalities. If such $\alpha$ and $y$ exist, multiplying the inequality for each agent $i$ by $b_i/z_i$ and summing gives $(b^\top\alpha)\sum_ib_iy_i/z_i>b^\top\alpha$, so \Cref{eq:pf} is violated. Conversely, suppose that $y\in Z$ violates \Cref{eq:pf}, and let $\rho_i=y_i/z_i$. Then $b^\top\rho>1$. Choose $\lambda>0$ with $\alpha=\lambda\rho\in[0,1]^n$. For every $i$, we have $(b^\top\alpha)y_i=\lambda(b^\top\rho)\rho_iz_i=(b^\top\rho)\alpha_iz_i\ge\alpha_iz_i$, with strict inequality if $\alpha_i>0$. For bads, the same choice works unless $y=0$, in which case we take $\alpha=\one$.
\end{proof}

Hence, for axes-cutting public bads, computing a rational allocation with $z>0$ that no coalition with fractional participation can improve upon is PLS-complete, and it remains so if the allocation may use algebraic probabilities~\citep{PB}.

\subsection{Certifying Each Comparison Separately}\label{sec:cert}
The proof of \Cref{prop:impl} uses the same weights $b_i/z_i$ to rule out every comparison. To guarantee a group criterion, it suffices to find, for each comparison, some positive weights that rule out this comparison. These weights are needed only in the analysis. This weaker requirement is the common idea behind the results for the three settings in which an equilibrium is irrational or hard to compute.

\paragraph{Private chores.}
Coalitions $S,T$ do not violate GF for an allocation $x$ with profile $z$ if there are weights $\omega\in\R_{>0}^n$ with
\begin{equation}\label{eq:pool}
 \frac{b(T)}{b(S)}\sum_{i\in S}\omega_i z_i
 \ \le\ \sum_g\Big(\sum_{j\in T}x_{jg}\Big)\min_{i\in S}\omega_i c_{ig}.
\end{equation}
Indeed, the right side is the least total weighted cost at which $S$ can perform the chores of $T$, and the left side is the weighted sum of the benchmarks.

\paragraph{Public bads.}
Coalitions $S,D$ do not violate 1-GHR for an allocation with profile $z$ if there are weights $w\in\R_{>0}^n$ such that $w^\top z=\min_{y\in Z}w^\top y=1$ and
\begin{equation}\label{eq:badcert}
              \frac{b(D)}{b(S)}\sum_{i\in S} w_i z_i=\sum_{i\in D}w_i z_i .
\end{equation}
Indeed, the bounds in \Cref{def:ghr} then have the weighted sum $r\sum_{i\in S}w_iz_i+\sum_{i\notin S\cup D}w_iz_i=w^\top z=1$, whereas every $y\in Z$ has weighted cost at least one.

\paragraph{Public goods.}
For public goods, a comparison is ruled out by weights under which every project has weighted value at most one, but the utilities required by the comparison have a weighted sum greater than one.

\section{Computing Fair Allocations of Divisible Resources}\label{sec:compute}
This section proves the entries of \Cref{tab:main} for equal entitlements that are marked as new, and explains the entries for fair share. It also relates the BE core for private chores to equilibrium.

\subsection{Private Goods and Private Chores}\label{sec:ch}
For private goods, \citet{Orl10} computes an equilibrium in strongly polynomial time for arbitrary entitlements. By \Cref{prop:impl}, this proves all entries of \Cref{tab:main} for private goods.

For private chores, \citet{DC} proves that computing a CEEI allocation is CLS-complete, and that computing one that maximizes the product of costs over the Pareto frontier is NP-hard. However, \citet{DC} also computes an allocation that is EF, PO and in the core in strongly polynomial time. This allocation need not be a CEEI allocation, even for two agents and two chores. We show that it is nevertheless group fair.

\begin{theorem}[Group fairness for private chores]\label{thm:ch}
For equal entitlements, a rational GF allocation of private chores can be computed in strongly polynomial time.
\end{theorem}

Since GF implies GEF, EF, the core, proportionality and PO, the allocation satisfies all of these criteria. For $0<\varepsilon\le1$, one can additionally require it to be part of an $\varepsilon$-approximate CEEI, in which each agent performs only chores that minimize her ratio of cost to price and her earnings are within a factor $1\pm\varepsilon$ of the average. The number of arithmetic operations is then polynomial in $n$, $m$ and $1/\varepsilon$.

\begin{proof}
Let $x$ be the allocation computed by the algorithm of \citet{DC}, and let $z$ be its profile. Fix nonempty coalitions $S,T$ and let $r=|T|/|S|$. We verify \Cref{eq:pool} by applying the comparison lemma of \citet{DC} to the vector $h=r\one_S-\one_T$. This is possible because the coordinates of $h$ sum to zero and every nonzero sum of a subset of them is a multiple of $1/|S|$, so it has absolute value at least $1/n$. The lemma gives weights $\omega\in\R_{>0}^n$ such that, for $p_g=\min_{i\in N}\omega_ic_{ig}$,
\[
    r\sum_{i\in S}\omega_iz_i-\sum_{j\in T}\omega_jz_j
      \ \le\ \sum_g p_g-\sum_{j\in N}\omega_jz_j .
\]
Each agent $j$ satisfies $\omega_jz_j\ge p^\top x_j$ by the definition of $p$, and $\sum_gp_g=\sum_{j\in N}p^\top x_j$. Therefore,
\[
        r\sum_{i\in S}\omega_iz_i
        \ \le\ \sum_{j\in N}p^\top x_j-\sum_{j\notin T}\omega_jz_j
        \ \le\ \sum_{j\in T} p^\top x_j .
\]
Since $p_g\le\min_{i\in S}\omega_ic_{ig}$, this implies \Cref{eq:pool}. The coalitions $S,T$ were arbitrary and the algorithm does not depend on them, so $x$ is GF. The guarantee on approximate CEEI is part of the result of \citet{DC}, and $\varepsilon=1$ gives the theorem.
\end{proof}

An approximate CEEI alone does not suffice. \citet{DC} shows that a very accurate approximate CEEI can have an allocation outside the core, even if this allocation is integral, strictly envy-free and minimizes the total cost.

\subsection{Public Goods}\label{sec:goods}
For public goods, 1-GHR is more demanding than the core. Suppose that there are five agents with equal entitlements, $|S|=2$ and $|D|=1$. The core requires that $S$ cannot improve by spending two fifths of the budget, and that $S\cup D$ cannot improve by spending three fifths of it. In contrast, 1-GHR requires that no allocation of the \emph{entire} budget improves on $3/2$ times the current utilities of the members of $S$ without harming the two bystanders.

\begin{theorem}[Group harm ratio for public goods]\label{thm:good}
For divisible public goods, a rational allocation satisfying 1-GHR can be computed in polynomial time, and in strongly polynomial time for equal entitlements.
\end{theorem}

The allocation is also in the core and satisfies 1-EGHR, 1-IHR and PO, since 1-GHR implies these criteria. The proof in \Cref{app:public} extends the two algorithms of \citet{PG} for the core, and we now explain the main idea. Multiplying the bounds on $y$ in \Cref{def:ghr} by $b(S)$ gives
\begin{equation}\label{eq:alph}
 b(S)\,y_i\ge\alpha_iz_i\quad(i\in N),\qquad\text{where}\quad
 \alpha_i=\begin{cases}b(S)+b(D)&\text{for }i\in S,\\0&\text{for }i\in D,\\b(S)&\text{otherwise}.\end{cases}
\end{equation}
For equal entitlements, every $\alpha_i$ is a multiple of $1/n$. The core corresponds to the case where $\alpha$ is the incidence vector of a coalition. Hence it suffices to rule out all comparisons given by vectors $\alpha$ on a grid.
\begin{itemize}
\item \emph{Polynomial time.} If an allocation with common denominator $q$ violates such a comparison, some agent gains at least a fixed multiple of $1/q$. An approximate equilibrium that is accurate enough relative to its denominator therefore satisfies all of them. We find such an allocation by choosing the denominator together with the numerators.
\item \emph{Strongly polynomial time.} The algorithm of \citet{PG} maintains a subspace containing the incidence vectors of all coalitions for which it has not yet found a certificate. We show that it also works for vectors on a grid with spacing $1/K$, using a number of operations polynomial in $n$, $m$ and $\log K$. For equal entitlements, $K=n$.
\end{itemize}

The polynomial-time algorithm applies to more general sets of feasible profiles (\Cref{prop:poly}), such as those arising from funding caps. In that generality, 1-GHR need not imply every notion of the core. For example, a coalition that controls part of the budget but faces the original caps can have other options~\citep{KP26}.

\paragraph{Welfare.}
\citet{EFS} show that 1-GHR implies a constant approximation of the maximum Nash welfare for equal entitlements. In \Cref{app:welfare}, we determine the best possible factor for every vector of entitlements. It is always at most two.

\subsection{Public Bads}\label{sec:bad}
\begin{theorem}[Group harm ratio for public bads]\label{thm:bad}
Under polynomial-time search reductions, computing a rational allocation satisfying 1-GHR on axes-cutting instances is CLS-complete. The same holds for 1-EGHR.
\end{theorem}

Both hardness results hold for equal entitlements, even if every alternative imposes a positive cost on at most two agents. Membership holds for arbitrary entitlements, and the proof gives a single allocation that satisfies both criteria and is in the BE core.

\begin{proof}
\emph{Membership.} Let $H$ be a common denominator of the shares $b_i$. By the results of \citet{PB} on their linear programming test, the following problem is in CLS. Compute a rational allocation with profile $z>0$ such that, for every integer vector $d$ with $\norm d\le H$ and $b^\top d=0$, there are weights $w\in\R_{>0}^n$ with
\[
          w^\top z=\min_{y\in Z}w^\top y=1\qquad\text{and}\qquad
          \sum_{i\in N} d_iw_i z_i=0 .
\]
For $S,D$ as in \Cref{def:ghr}, let $d=H\big(b(D)\one_S-b(S)\one_D\big)$. This vector is integral, satisfies $\norm d\le H$, and $b^\top d=H\big(b(D)b(S)-b(S)b(D)\big)=0$. Dividing the second equation by $Hb(S)$ gives \Cref{eq:badcert}, so $S,D$ do not violate 1-GHR. By another result of \citet{PB}, the allocation is also in the BE core.

\emph{Hardness.} The reduction of \citet{PB} proving CLS-hardness for the BE core with equal entitlements uses only the following property of the profile $z$. For every $S$ with $|S|=n/2$, there is no $y\in Z$ with
\[
      y_i\le 2z_i\quad(i\in S)\qquad\text{and}\qquad
      y_i=0\quad(i\notin S)
\]
and a strict inequality for some $i\in S$. Every allocation satisfying 1-EGHR has this property, since we can take $D=N\setminus S$, for which $|D|=|S|$ and $r=2$. Hence computing an allocation satisfying 1-EGHR, or the stronger 1-GHR, is CLS-hard.
\end{proof}

The hardness proof relies on comparisons in which $S$ and $D$ together contain all agents. It therefore says nothing about 1-IHR. Together with PO, 1-IHR can be achieved in CLS by the theorem, but we do not know whether it is easier.

\paragraph{Fair share.}
The last row of \Cref{tab:main} does not require an equilibrium for any of the settings. For public goods, an allocation in the core suffices. For the other settings, we start from an allocation that gives every agent her fair share and then compute a PO allocation in which no agent is worse off, by optimizing the sum of utilities or costs over all such allocations. We can start from the allocation $x_{ig}=b_i$ for private resources. For public bads, we give a $b_i$ fraction of the unit to a cheapest axis of each agent $i$, so that $z_i=b_i\ell_i$. The linear programs can be solved in strongly polynomial time by the algorithm of \citet{OAI}.

\paragraph{The completion core.}
On general instances of public bads, \citet{PB} compute an allocation in the completion core in strongly polynomial time for arbitrary entitlements, by applying the algorithm of \citet{PG} to the savings $c_i^{\max}-c_{ig}$.

\subsection{The BE Core for Private Chores}\label{sec:beprivate}
\Cref{def:cores} also applies to private chores if we take $Z$ to be their set of feasible profiles. By the discussion in \Cref{sec:baselines}, the resulting BE core is contained in the core. While an allocation in the core can be computed in strongly polynomial time, the BE core is as difficult as equilibrium.

\begin{theorem}[BE core for private chores]\label{thm:be}
For private chores with equal entitlements, computing an allocation in the BE core and computing a CEEI allocation are polynomial-time equivalent. Both problems are CLS-complete.
\end{theorem}

\citet{DC} proves that computing a CEEI allocation is CLS-complete, so it suffices to show the equivalence. One direction is immediate, since every CEEI allocation is in the BE core by \Cref{prop:impl}. For the other, we compute an allocation in the BE core of the $2$-fold replica of the instance, and then give each agent the average of the bundles of her two copies. \Cref{app:beproof} shows that this is a CEEI allocation. Unlike in \Cref{thm:rep}, the two copies of an agent may receive different bundles, since the allocation is the output of an arbitrary algorithm for the BE core.

\section{Arbitrary Entitlements}\label{sec:weights}
For private goods, the algorithm of \citet{Orl10} computes an equilibrium in strongly polynomial time for arbitrary entitlements. For private chores, computing an equilibrium for arbitrary entitlements is CLS-complete, where membership is due to \citet{CGMM21,CGMM22} and hardness to \citet{LMTYZ26} and \citet{KMN26}. \citet{DC} strengthens the hardness to equal entitlements. For equal entitlements, we circumvented equilibrium by asking only for the group criteria. For arbitrary entitlements, this does not help. \citet{DC} proves that the following two problems are each CLS-hard for private chores, namely computing an allocation that is EF and PO, and computing an allocation in the core.

\begin{corollary}[Group criteria for private chores]\label{cor:w}
Under polynomial-time search reductions, computing a GF allocation of private chores with arbitrary entitlements is CLS-complete. The same holds for GEF.
\end{corollary}
\begin{proof}
An equilibrium allocation satisfies GF by \Cref{prop:impl} and can be computed in CLS, which gives membership. GF implies GEF. GEF implies EF and PO, by taking $|S|=|T|=1$ and $S=T=N$. Hence both problems are CLS-hard by the result of \citet{DC} for EF and PO.
\end{proof}

\paragraph{Public goods.}
For public goods, the core can be computed in strongly polynomial time for arbitrary entitlements~\citep{PG}, whereas \Cref{thm:good} gives only a polynomial-time algorithm for 1-GHR. The reason is the size of the grid in \Cref{sec:goods}. For the core, the vectors $\alpha$ are incidence vectors for any entitlements. For 1-GHR, they are multiples of $1/K$, where $K$ is a common denominator of the shares $b_i$. The number of operations of our algorithm depends on $\log K$ and thus on the encoding length of the entitlements. We do not know whether this can be avoided.

\paragraph{Mixed manna.}
With \emph{mixed manna}, the same private item can be a good for one agent and a chore for another. The core can then be empty. Consider three agents with equal entitlements and one item with utilities $1$, $1$ and $-1$. One of the first two agents receives at most half of the item. Together with the third agent, she is entitled to two thirds of it. If she takes this share entirely, she is better off and the third agent, who then receives nothing, is no worse off, so this coalition blocks~\citep{DC}. \citet{BMSY17} use this instance to show that an equilibrium allocation need not be in the core.

The \emph{weak core} excludes only deviations in which every member of the coalition is strictly better off. For equal entitlements, \citet{DC} computes an allocation of mixed manna that is EF, PO and in the weak core in polynomial time. This allocation is in the core if every allocation gives some agent negative utility, if some allocation gives all agents positive utility, or if the instance is \emph{null}, that is, zero utility for all agents is feasible and Pareto optimal. Computing an equilibrium is CLS-complete~\citep{DC}, but only instances in which every allocation gives some agent negative utility are hard. For all other instances, \citet{GM20} state polynomial-time solvability, and \citet{DC} gives a strongly polynomial-time algorithm. For arbitrary entitlements, computing an allocation that is EF and PO, or one in the weak core, is CLS-complete~\citep{DC}.

\section{Verifying Fairness}\label{sec:check}
How hard is it to verify that a given allocation is fair? For most criteria, this is easy if a single comparison can be checked by a linear program and there are few comparisons. For EF, we compare all pairs of agents, and for PO we solve one linear program. For PF, we check that $z>0$ and then optimize the linear function in \Cref{eq:pf} over $Z$. For 1-IHR, we solve one linear program for each of the $n(n-1)$ choices of $S$ and $D$, as \citet{EFS} observe for goods.

For criteria that involve all coalitions, there are exponentially many comparisons. \Cref{tab:verify} shows that verification is then typically hard, even when a fair allocation can be computed in strongly polynomial time. The exception is the completion core on axes-cutting instances. There, a proper coalition can always choose an axis of an agent outside it, which is ideal for all its members, and \citet{PB} show that it suffices to check at most $n^2$ coalitions together with PO.

\begin{table}[!ht]
\centering\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.3}
\setlength{\arrayrulewidth}{.8pt}\arrayrulecolor{white}
\begin{tabular}{@{}ll|C{2.4cm}|C{3.7cm}|l@{}}
\arrayrulecolor{black}\specialrule{.08em}{0pt}{2pt}\arrayrulecolor{white}
\textbf{Setting}&\textbf{Criterion}&\textbf{Computing}&\textbf{Verifying}&\textbf{Source}\\
\arrayrulecolor{black}\specialrule{.05em}{1pt}{2pt}\arrayrulecolor{white}
Public goods&Core&\easy{Strongly poly.}&\hard{Strongly coNP-complete}&\citep{PG}\\\hline
&1-GHR, 1-EGHR&\easy{Strongly poly.}&\hard{Strongly coNP-complete}&\Cref{thm:good,thm:verify}\\\hline
Private chores&Core&\easy{Strongly poly.}&\hard{Strongly coNP-complete}&\citep{DC}\\\hline
&GF&\easy{Strongly poly.}&\hard{Strongly coNP-complete}&\Cref{thm:ch,thm:verify}\\\hline
Public bads&BE core&\hard{CLS-complete}&\hard{Strongly coNP-complete}&\citep{PB}\\\hline
&Zero-externality core&\hard{CLS-complete}&\hard{Strongly coNP-complete}&\citep{PB}\\\hline
&1-GHR, 1-EGHR&\hard{CLS-complete}&\hard{Strongly coNP-complete}&\Cref{thm:bad,thm:verify}\\\hline
&Completion core&\easy{Strongly poly.}&\easy{Strongly poly.}&\citep{PB}\\\hline
General public bads&Completion core&\easy{Strongly poly.}&\hard{Strongly coNP-complete}&\citep{PB}\\
\arrayrulecolor{black}\specialrule{.08em}{2pt}{0pt}
\end{tabular}
\caption{Computing a rational allocation and verifying a given one, for equal entitlements. Public bads are axes-cutting except in the last row.}\label{tab:verify}
\end{table}

\begin{theorem}[Verification]\label{thm:verify}
For equal entitlements, verifying whether a given allocation of private chores satisfies GF is strongly coNP-complete. The same holds for 1-GHR and for 1-EGHR, both for public goods and for public bads.
\end{theorem}

The hardness results hold even for allocations with strong properties. For private chores, all costs can be in $\{1,2\}$, and the allocation can be integral, strictly envy-free, of minimum total cost, and in the core. For public resources, the allocation can use a single alternative, be PO, and be in the core for goods or in the zero-externality core for bads. Thus GF and 1-GHR are hard to verify for reasons beyond the hardness of verifying the core. \Cref{app:checks} gives the proofs, which reduce from three-dimensional matching.

\paragraph{Definition of CLS.}
Since the BE core and 1-GHR for public bads are hard to verify, the definition of CLS matters. As stated in \Cref{sec:sources}, we follow \citet{ABFSTZ26} and define PLS, CLS and PPAD through polynomial-time reductions to their canonical complete problems, without requiring that solutions be verifiable in polynomial time. If one requires this, the completeness results hold for the following refinements, whose solutions can be verified in polynomial time. For strictly positive PF with algebraic probabilities, we ask for rational ones. For private chores, we ask for an allocation together with equilibrium prices, also when the original problem asks for an allocation in the BE core. For the BE core, the zero-externality core, 1-GHR and 1-EGHR for public bads, we ask for an allocation that passes the linear programming test of \citet{PB}. Hardness carries over, since every solution to a refinement is a solution to the original problem. \citet{FGHS23} prove that $\mathrm{CLS}=\mathrm{PPAD}\cap\mathrm{PLS}$ for problems whose solutions can be verified in polynomial time. The equality extends to our definition. A problem in both PPAD and PLS reduces to the canonical complete problems of both classes, whose solutions can be verified in polynomial time. It therefore also reduces to the problem of solving either of the two resulting instances, which is verifiable and in both classes.

\section{Indivisible Private Items}\label{sec:integral}
We now turn to indivisible private items. An integral allocation is a partition $A=(A_1,\ldots,A_n)$ of the items, where $A_i$ is the bundle of agent $i$. We write $a_i(X)=\sum_{g\in X}a_{ig}$ for a set $X$ of items. An integral allocation is PO if no other integral allocation is a Pareto improvement on its profile, and \emph{fractionally Pareto optimal} (fPO) if no fractional allocation is.

\subsection{Envy-Freeness and Proportionality up to One Item}\label{sec:ef1}
An integral allocation is \emph{envy-free up to one item} (EF1) if any envy of agent $i$ toward agent $j$ can be eliminated by removing at most one item, from $A_j$ for goods and from $A_i$ for chores. EF1 for goods is implicit in the work of \citet{LMMS} and was defined by \citet{Budish}. The allocation is \emph{proportional up to one item} (PROP1) if every agent $i$ receives her proportional share after adding at most one good from outside $A_i$, or after removing at most one chore from $A_i$. For arbitrary entitlements, both criteria compare utilities or costs per unit of entitlement.

\paragraph{Supporting weights.}
Let $\lambda\in\R_{>0}^n$. An allocation is \emph{supported} by $\lambda$ if every item $g$ goes to an agent maximizing $\lambda_iv_{ig}$ for goods, or minimizing $\lambda_ic_{ig}$ for chores. A supported allocation optimizes the weighted sum of utilities or costs over all fractional allocations, so it is fPO. Conversely, every fPO allocation is supported by some weights~\citep{SSH}.

\paragraph{Known results.}
For goods, \citet{CKMPSW19} show that allocations maximizing Nash welfare are EF1 and PO, where one first maximizes the number of agents with positive utility and then the product of their utilities, and \citet{BKV18} prove that EF1 and fPO allocations exist. \citet{IG} compute them in strongly polynomial time. For chores, \citet{MaharaChores} proves that EF1 and fPO allocations exist, and \citet{IC} proves that computing one is PPAD-complete, even if each agent has at most three distinct costs, all of them positive. The hardness proof relies on the supporting weights that fPO guarantees. It does not apply to PO, for which the complexity is open. In contrast, \citet{AMS} compute a PROP1 and fPO allocation in strongly polynomial time, even for mixed manna and arbitrary entitlements.

\subsection{A Price Condition for Goods and Chores}\label{sec:priceint}
Algorithms for EF1 and fPO allocations typically ensure a stronger condition in terms of prices, which was introduced by \citet{BKV18} for goods and used by \citet{EPS22} for chores. We state it for mixed manna, which covers both cases, and show that it also protects groups.

Let $v_{ig}\in\R$ be the utility of agent $i$ for item $g$, so that $v_{ig}=-c_{ig}$ for a chore, and let $v_i(X)=\sum_{g\in X}v_{ig}$. Consider an allocation supported by weights $\lambda$, that is, every item $g$ goes to an agent $i$ with $\lambda_iv_{ig}=p_g$, where $p_g=\max_{k\in N}\lambda_kv_{kg}$. We call $p_g$ the price of $g$ and write $p(X)=\sum_{g\in X}p_g$. Let $A_i^-$ be the bundle obtained from $A_i$ by removing an item of highest positive price, if there is one, and let $A_i^+$ be the bundle obtained by removing an item of lowest negative price, if there is one. The condition is that, for some $h\in\R$,
\begin{equation}\label{eq:interval}
                   p(A_i^-)\ \le\ h b_i\ \le\ p(A_i^+)\qquad(i\in N).
\end{equation}
Such an $h$ exists if and only if $p(A_j^-)/b_j\le p(A_i^+)/b_i$ for all $i,j\in N$. Since $\lambda_iv_i(A_i^+)=p(A_i^+)$ and $\lambda_iv_i(A_j^-)\le p(A_j^-)$, this implies $v_i(A_j^-)/b_j\le v_i(A_i^+)/b_i$. For goods, $A_i^+=A_i$ and we obtain EF1. For chores, $A_j^-=A_j$ and we obtain EF1 as well. For mixed manna, we obtain EF$[1,1]$~\citep{SHS23}, which allows removing one item from each of the two bundles.

\begin{proposition}[Groups]\label{prop:int}
Let \Cref{eq:interval} hold for a supported allocation, and let $S,T\subseteq N$ be nonempty. No fractional division of the items in $\bigcup_{j\in T} A_j^-$ among the members of $S$ is a Pareto improvement on the benchmarks $\frac{b(T)}{b(S)}v_i(A_i^+)$ for $i\in S$.
\end{proposition}
\begin{proof}
By \Cref{eq:interval},
\[
  \sum_{j\in T}p(A_j^-)\ \le\ h\, b(T)\ \le\ \frac{b(T)}{b(S)}\sum_{i\in S}p(A_i^+)
  \ =\ \frac{b(T)}{b(S)}\sum_{i\in S}\lambda_iv_i(A_i^+).
\]
In any division of the items in $\bigcup_{j\in T}A_j^-$, the utilities of the members of $S$, weighted by $\lambda$, sum to at most the left side, by the definition of the prices. The right side is the weighted sum of the benchmarks. Since the weights are positive, the division is not a Pareto improvement.
\end{proof}

For chores, computing a supported allocation satisfying \Cref{eq:interval} is PPAD-complete, also for arbitrary entitlements~\citep{IC}. For goods, such an allocation need not exist, although EF1 and fPO allocations do. Suppose that agent $1$ is the only one with a positive value for goods $1$ and $2$, and that agents $2$ and $3$ value only good $3$. Every supported allocation gives goods $1$ and $2$ to agent $1$ at positive prices, and nothing to one of the other two agents. Removing one good from the bundle of agent $1$ still leaves a bundle of positive price.

\paragraph{Removing items before or after a division.}
In \Cref{prop:int}, goods are removed from the bundles of $T$ \emph{before} the division. The statement fails if each member of $S$ instead removes one good from the bundle that she receives. Consider six agents with equal entitlements and identical utilities, where three agents have two goods of values $100$ and $1$ each, and the other three have one good of value $1$ each. Any equal weights support this allocation, and \Cref{eq:interval} holds. The latter three agents can divide the goods of the former three into bundles with values $(100,100)$, $(100,1)$ and $(1,1)$. After removing the most valuable good from each of these, the values are $100$, $1$ and $1$, which is a Pareto improvement on $1$, $1$ and $1$.

For chores, each member of $S$ removes a chore from her own bundle. \citet{AR} define \emph{group envy-freeness up to one item} (GEF1), in which this chore is also removed from the bundle that she receives in the division, if it is there. In \Cref{app:overlap}, we show that a supported allocation of chores satisfying \Cref{eq:interval} satisfies GEF1 for equal entitlements. Since GEF1 implies EF1, computing a GEF1 and fPO allocation of chores is PPAD-complete.

\subsection{The Core up to One Item}\label{sec:round}
We now relax the core for indivisible items. For each agent $i$, let $\hat A_i$ be a bundle obtained from $A_i$ by adding at most one good that is not in $A_i$, or by removing at most one chore. We may add the same good for several agents, since the bundles $\hat A_i$ only serve as benchmarks.

\begin{definition}[Core up to one item]\label{def:core1}
An integral allocation $A$ is in the \emph{core up to one item} if there are bundles $\hat A_i$ as above such that no coalition $S$ can obtain a Pareto improvement on the benchmarks $a_i(\hat A_i)$ for $i\in S$ by dividing a $b(S)$ fraction of every item among its members.
\end{definition}

The bundles $\hat A_i$ are chosen once and do not depend on the coalition, and coalitions may divide the items fractionally.

\begin{theorem}[Core up to one item]\label{thm:round}
For equal entitlements, an fPO allocation in the core up to one item can be computed in strongly polynomial time, both for indivisible private goods for which every agent has a positive value for some good and for indivisible private chores.
\end{theorem}

For goods, the proof applies to arbitrary entitlements. The rounding procedure is due to \citet{AMS}, and \citet{FSV} obtain a similar guarantee for goods through a different procedure. The new observation is that this rounding also preserves the core up to one item.

\begin{proof}
\emph{Fractional allocation.} We first compute a fractional allocation $x$ in the core that is supported by weights $\lambda\in\R_{>0}^n$. Goods without value for any agent and chores for which some agent has zero cost can be assigned separately (\Cref{app:edges}), so we may assume that all prices $p_g$ are positive, where $p_g=\max_i\lambda_iv_{ig}$ for goods and $p_g=\min_i\lambda_ic_{ig}$ for chores. For goods, an equilibrium allocation computed by the algorithm of \citet{Orl10} has these properties. For chores, we use the algorithm of \citet{DC}, which also provides supporting weights.

\emph{Eliminating cycles.} Consider the bipartite graph between agents and items with an edge $\{i,g\}$ whenever $x_{ig}>0$, and assign to this edge the payment $p_gx_{ig}$. If the graph contains a cycle, we alternately increase and decrease the payments along the cycle by the same amount, until the payment on some edge becomes zero. This changes neither the total payment for any item nor the total payment of any agent. Since the allocation remains supported by $\lambda$, the utility or cost of agent $i$ equals her total payment divided by $\lambda_i$ and does not change either. Each step removes an edge, so after polynomially many steps the graph is a forest, and the allocation has the same profile and is still in the core.

\emph{Rounding.} Root each tree of the forest at an agent. The neighbors of an agent are then her child items and at most one parent item.
\begin{itemize}
\item For goods, we give every item to its parent agent. Compared to $x$, an agent loses at most her fraction of her parent item. If she has a parent item, let $\hat A_i$ be $A_i$ together with this item, and otherwise let $\hat A_i=A_i$. Then $v_i(\hat A_i)\ge v_i(x_i)$.
\item For chores, we give every item that has a child agent to one of its child agents, and every other item to its parent agent, who already performs all of it. Compared to $x$, an agent gains at most the remainder of her parent item. If she receives her parent item, let $\hat A_i$ be $A_i$ without this item, and otherwise let $\hat A_i=A_i$. Then $c_i(\hat A_i)\le c_i(x_i)$.
\end{itemize}
In both cases, every item goes to an agent who had a positive fraction of it, so the integral allocation is supported by $\lambda$ and hence fPO. Every agent is at least as well off under $\hat A_i$ as under $x_i$. A Pareto improvement on the benchmarks $a_i(\hat A_i)$ for a coalition $S$ would therefore be one on the profile of $x$, which contradicts that $x$ is in the core.

\emph{Running time.} Both algorithms for the fractional allocation are strongly polynomial. Removing the cycles requires polynomially many additions and subtractions of the initial payments, and the resulting numbers have polynomial bit length, since a common denominator of the payments is preserved.
\end{proof}

Taking $S=\{i\}$ shows that the core up to one item implies PROP1. It does not imply EF1. In the core, a coalition can claim a fraction of every item, whereas EF1 compares an agent with the owner of a particular bundle.

\begin{example}[The core up to one item does not imply EF1]\label{ex:core1}
Consider three agents with equal entitlements and six identical items. All integral allocations are fPO, since the sum of the utilities or costs is constant.

Let the items be chores of cost one, and let the bundles have sizes $3$, $3$ and $0$. Removing one chore from each of the first two bundles gives the benchmarks $2$, $2$ and $0$. A coalition $S$ must perform $2|S|$ units of chores, whereas its benchmarks sum to at most $2|S|$, so it does not block. However, each of the first two agents envies the third even after removing a chore.

Let the items be goods of value one, and let the bundles have sizes $1$, $1$ and $4$. Adding one good to each bundle gives the benchmarks $2$, $2$ and $5$. A coalition $S$ is entitled to $2|S|$ units of goods, whereas its benchmarks sum to at least $2|S|$, so it does not block. However, the first two agents envy the third even after removing a good from her bundle.
\end{example}

\paragraph{Arbitrary entitlements.}
For goods and arbitrary entitlements, EF1 and PROP1 can be incompatible, as \citet{CISZ21} show in a stronger form. Consider four agents with shares $0.97$, $0.01$, $0.01$ and $0.01$ and three identical goods of value one. Some agent receives nothing, so by EF1 no agent receives more than one good. The first agent then has at most two goods after adding one, but her proportional share is $2.91$. Since the core up to one item implies PROP1, it can also be incompatible with EF1.

\subsection{Other Relaxations}\label{sec:other}
\paragraph{Mixed manna.}
For mixed manna, EF1 allows removing at most one item from either of the two bundles. Even for equal entitlements, EF1 and fPO allocations need not exist~\citep{MS26}. Two relaxations of EF1 are compatible with fPO. One is EF$[1,1]$. The other is IXEF1, which combines two criteria of \citet{BV26} and requires that any envy can be eliminated by adding or removing at most one item in the bundle of the envious agent, and also by adding or removing at most one item in the envied bundle~\citep{IX}. For equal entitlements, computing an fPO allocation satisfying either of them is PPAD-complete~\citep{IC}.

\paragraph{Public resources.}
For indivisible public resources, several relaxations have been studied. If one alternative must be chosen for each of several issues, maximizing Nash welfare, again after maximizing the number of agents with positive utility, gives a PO allocation that is proportional up to changing the decision on one issue~\citep{CFS}. Applied to savings, this result gives an analogous guarantee for costs. For each agent, changing the decision on at most one issue can reduce her cost to at most $1/n$ times her minimum total cost plus $1-1/n$ times her maximum total cost. In participatory budgeting, a set of projects must be selected subject to a budget constraint. \citet{FMS18} study approximate notions of the core for this setting. A different relaxation evaluates the selected projects after adding one more project for each agent. This idea is due to \citet{PPS21}, and \citet{MSWW22} introduce the term \emph{additament} for the added project. In the resulting \emph{additament core}, a coalition blocks only if each member strictly prefers the deviation to the selected projects and weakly prefers it to the selected projects together with her additament, which is her favorite project among those not selected. \citet{PBplus} prove that an outcome in the \emph{additament core$^+$}, which also excludes fractional deviations, always exists at the Droop quota.

\section{Open Questions}\label{sec:open}
Two entries for equal entitlements in \Cref{tab:main,tab:int} are open, one for public bads and one for indivisible chores.

\begin{openquestion}[label={oq:ihr}]
What is the complexity of computing a rational allocation of public bads that satisfies 1-IHR and PO on axes-cutting instances with equal entitlements?
\end{openquestion}

The problem is in CLS by \Cref{thm:bad}, and a given allocation can be verified by solving one linear program for each ordered pair of agents and one for PO. The hardness proof of \Cref{thm:bad} uses comparisons in which $S$ and $D$ together contain all agents, so it does not apply here.

\begin{openquestion}[label={oq:po}]
What is the complexity of computing an EF1 and PO allocation of indivisible private chores?
\end{openquestion}

The first two rows of \Cref{tab:int} differ only in whether a Pareto improvement may divide the chores. The hardness for fPO relies on the supporting weights that fPO guarantees.

For arbitrary entitlements, one question about goods remains. The analogous question for the core has a positive answer~\citep{PG}.

\begin{openquestion}[label={oq:ghr}]
For arbitrary entitlements, can a rational 1-GHR allocation of divisible public goods be computed in strongly polynomial time?
\end{openquestion}

\appendix
\section{Replication and the BE Core for Private Chores}\label{app:rep}
This appendix proves \Cref{thm:rep,thm:be}. Entitlements are equal in both. We use the following consequence of \Cref{sec:pf}. An allocation of private goods or chores with profile $z>0$ is a CEEI allocation if and only if, whenever agent $i$ receives a positive amount of item $g$, agent $i$ has the maximum ratio $v_{ig}/z_i$ among all agents for goods, or the minimum ratio $c_{ig}/z_i$ for chores.

\subsection{Replication}\label{app:rep1}
\begin{proof}[Proof of \Cref{thm:rep}]
Let $x$ be the allocation and $z>0$ its profile. If $x$ is a CEEI allocation, its $k$-fold replica is a CEEI allocation of the $k$-fold replica of the instance, with all prices divided by $k$. By \Cref{prop:impl}, (i) implies (ii). GF implies both GEF and the core, so (ii) implies (iii) and (iv). We show that each of (iii) and (iv), restricted to powers of two, implies (i).

\emph{(iii) implies (i).} Suppose that $x$ is not a CEEI allocation. Then there are agents $i,j$ and an item $g$ with $x_{ig}>0$ such that $v_{ig}/z_i<v_{jg}/z_j$ for goods, or $c_{ig}/z_i>c_{jg}/z_j$ for chores. In the $k$-fold replica, let $T$ consist of all $k$ copies of $i$, and let $S$ consist of $k-1$ copies of $i$ and one copy of $j$. The coalition $T$ has the bundle $kx_i$. We divide it among the members of $S$, whose benchmarks are $z_i$ and $z_j$.

First suppose that $a_{ig}>0$, and choose a power of two $k\ge2$ with $kx_{ig}\ge z_i/a_{ig}$. We give $z_i/a_{ig}$ units of item $g$ to the copy of $j$. Her utility or cost is $z_ia_{jg}/a_{ig}$, which is strictly better than $z_j$ by the choice of $i$, $j$ and $g$. The rest of $kx_i$ has utility or cost $kz_i-z_i=(k-1)z_i$ for agent $i$. We divide it equally among the $k-1$ copies of $i$, who each obtain exactly $z_i$. This violates GEF.

Since costs are positive, the remaining case is that $v_{ig}=0<v_{jg}$ for goods. We choose a power of two $k\ge2$ with $kx_{ig}v_{jg}>z_j$ and give all $kx_{ig}$ units of good $g$ to the copy of $j$. The rest has utility $kz_i$ for agent $i$, so each of the $k-1$ copies of $i$ obtains $\frac{k}{k-1}z_i>z_i$. This violates GEF as well.

\emph{(iv) implies (i).} We give the proof for goods. The proof for chores reverses all inequalities. Suppose that $x$ is not a CEEI allocation. By \Cref{eq:pf}, there is an allocation with profile $y$ and $\frac1n\sum_iy_i/z_i>1$. Taking a convex combination with $x$ that has a sufficiently small weight on $x$, we may assume that all ratios $\rho_i=y_i/z_i$ are positive. Let $\bar\rho=\frac1n\sum_i\rho_i>1$. Choose $\lambda>0$ such that $\alpha_i=\lambda\rho_i<1$ for all $i$. Then
\[
         \Big(\frac1n\sum_j\alpha_j\Big)y_i=\lambda\bar\rho\,\rho_iz_i=\bar\rho\,\alpha_i z_i>\alpha_iz_i\qquad(i\in N).
\]
Since these inequalities are strict, they remain valid if we replace each $\alpha_i$ by a sufficiently close fraction $k_i/k$ with $1\le k_i<k$, where $k$ is a common power of two.

In the $k$-fold replica, consider the coalition of $k_i$ copies of each agent $i$. The replica has $nk$ agents and $k$ units of every item, so the coalition is entitled to $\kappa=\frac1n\sum_jk_j$ units of every item. It divides them as in the allocation with profile $y$, scaled by $\kappa$, and splits the resulting bundle of each agent $i$ equally among her $k_i$ copies. Each of these copies obtains
\[
 \frac{\kappa}{k_i}\,y_i=\frac{k}{k_i}\Big(\frac1n\sum_j\frac{k_j}{k}\Big)y_i>z_i .
\]
Hence the replica of $x$ is not in the core, and not even in the weak core.
\end{proof}

\subsection{The BE Core for Private Chores}\label{app:beproof}
\begin{proof}[Proof of \Cref{thm:be}]
By \Cref{prop:impl}, every CEEI allocation is in the BE core. For the other direction, consider an instance with $n$ agents and its $2$-fold replica. Let $\hat x$ be an allocation of the replica in the BE core. We show that averaging the bundles of the two copies of each agent gives a CEEI allocation of the original instance. This proves the equivalence, since the replica and the averages can be computed in polynomial time. By the result of \citet{DC} for CEEI, both problems are CLS-complete.

\emph{Two consequences of the BE core.} Let $S$ be a set of $n$ of the $2n$ copies, and let $0<t<1$. Multiply the costs of the copies in $S$ by $1+t$, and those of the other copies by $1-t$. We call the results the \emph{ceilings}. Then no allocation gives every copy a cost of at most her ceiling and some copy a cost strictly below it. If the strict inequality is for a copy in $S$, this is the definition of the BE core for $S$ and $\alpha=1-t$, since $b(S)=1/2$ and $(1-\alpha/2)/(1/2)=2-\alpha=1+t$. Otherwise, it is the definition for the complement of $S$ and $\alpha=1+t$. Moreover, it suffices to meet the ceilings in total for each agent. If the two copies of an agent together receive a bundle whose cost for her is at most the sum of their ceilings, we can divide it between them in proportion to their ceilings if these are not both zero. Each copy then meets her ceiling, and the inequalities are strict for all copies with positive ceilings if the inequality for the sum is strict. If both ceilings are zero, the bundle is empty, since costs are positive.

\emph{Both copies of an agent have the same cost.} Let $S$ contain the copy with the higher cost for each agent, choosing arbitrarily if the costs are equal. If the copies of an agent have costs $\zeta\ge\zeta'$, the sum of their ceilings is $(1+t)\zeta+(1-t)\zeta'=\zeta+\zeta'+t(\zeta-\zeta')$. If $\zeta>\zeta'$ for some agent, dividing the current bundles of every agent anew between her two copies therefore satisfies all ceilings, with a strict inequality, which is a contradiction. We write $z_i$ for the common cost of the two copies of agent $i$.

\emph{All costs are positive.} Suppose that $z_i=0<z_j$. Let $S$ contain both copies of $j$, no copy of $i$, and one copy of every other agent. The ceilings sum to $0$ for $i$, to $2(1+t)z_j>2z_j$ for $j$, and to the current total cost for every other agent. As before, we obtain a contradiction. Since at least one chore with positive costs remains, not all $z_i$ are zero, so all of them are positive.

\emph{Equilibrium.} Suppose that a copy of agent $i$ receives a positive amount of a chore $g$ for which $c_{ig}/z_i>c_{jg}/z_j$ for some agent $j$. Choose $S$ as in the previous step, and move $2tz_i/c_{ig}$ units of chore $g$ from the copies of $i$ to those of $j$, which is possible for sufficiently small $t>0$. The total cost of the copies of $i$ decreases by $2tz_i$ and equals the sum of their ceilings. The total cost of the copies of $j$ increases by $2tz_ic_{jg}/c_{ig}<2tz_j$ and is strictly less than the sum of their ceilings. For every other agent, nothing changes, and the current total cost equals the sum of the ceilings. This is a contradiction. Hence agents perform only chores for which they have the minimum ratio $c_{ig}/z_i$. Averaging the bundles of the two copies of each agent gives an allocation of the original instance with profile $z$ and the same property, which is a CEEI allocation.
\end{proof}

\section{Group Harm Ratio for Public Goods}\label{app:public}
This appendix proves \Cref{thm:good}. As explained in \Cref{sec:goods}, a violation of 1-GHR by $S,D$ and $y$ means that $b(S)y_i\ge\alpha_iz_i$ for all $i\in N$, with strict inequality for some $i\in S$, where $\alpha$ is defined in \Cref{eq:alph}. We have
\[
 b^\top\alpha=b(S)\big(b(S)+b(D)\big)+\big(1-b(S)-b(D)\big)b(S)=b(S).
\]
Hence it suffices to find an allocation such that, for every nonzero $\alpha\in[0,1]^n$ from a suitable grid, no $y\in Z$ satisfies
\begin{equation}\label{eq:frac}
    (b^\top\alpha)\,y_i\ge\alpha_i z_i\quad(i\in N)
\end{equation}
with at least one strict inequality. If $H$ is a common denominator of the shares $b_i$, the vectors $\alpha$ for all comparisons in 1-GHR have entries in $\{0,1/H,\ldots,1\}$. The product of the denominators of the shares is such an $H$ of polynomial bit length, and $H=n$ suffices for equal entitlements. The two parts of the theorem follow from \Cref{prop:poly} and \Cref{lem:grid}, respectively.

\subsection{A Polynomial-Time Algorithm}\label{app:bit}
In this subsection, we allow more general sets of feasible profiles than in the rest of the paper. Let $P=\{x\in\R^l:Fx\le f\}$ be a nonempty bounded polytope, and let $Z=\{Ax:x\in P\}\subseteq\R_{\ge0}^n$, where $A$, $F$ and $f$ are rational. We assume that $Z$ contains a strictly positive point. The rows of $A$ may include constants, which we treat as the coefficients of an additional coordinate fixed to one.

\begin{proposition}\label{prop:poly}
Given $A$, $F$, $f$, rational shares $b>0$ with $\sum_ib_i=1$ and an integer $L\ge1$, one can compute in time polynomial in $L$ and the input length a rational $x\in P$ with $z=Ax>0$ such that no $y\in Z$ and no nonzero $\alpha\in[0,1]^n$ with a common denominator of at most $2^L$ satisfy \Cref{eq:frac} with at least one strict inequality.
\end{proposition}

We obtain the polynomial-time algorithm in \Cref{thm:good} by choosing $L$ with $H\le2^L$. For the proof, we first scale each row of $A$ such that its maximum over $P$ is one. This requires $n$ linear programs and does not affect \Cref{eq:frac}. For $u\in\R_{>0}^n$, let
\[
 F_b(u)=\max_{y\in Z}\sum_{i\in N} b_i\frac{y_i}{u_i}.
\]
By \Cref{eq:pf}, an allocation with profile $z>0$ is an equilibrium allocation if and only if $F_b(z)\le1$. We show that any violation of the proposition forces $F_b(z)$ to exceed one by a margin that depends only on the denominator of $x$, and then compute $x$ for which $F_b(z)$ exceeds one by less than this margin.

\begin{lemma}[Gap]\label{lem:gap}
One can compute an integer $C\ge1$ of polynomial bit length such that the following holds for all integers $q\ge1$ and all $x\in P$ for which $qx$ is integral and $z=Ax>0$. If some $y\in Z$ and some $\alpha$ as in \Cref{prop:poly} satisfy \Cref{eq:frac} with at least one strict inequality, then $F_b(z)\ge1+1/(Cq)$.
\end{lemma}
\begin{proof}
Write $\alpha=k/d$ for integers $0\le k_i\le d\le2^L$, and $b_i=h_i/H$ for integers $h_i\ge1$. Let $J=\sum_ih_ik_i$, so that $0<J\le H2^L$ and $\alpha_i/(b^\top\alpha)=Hk_i/J$. Let $E\ge1$ be a common denominator of the entries of $A$, $F$ and $f$, and let $\widetilde A=EA$, $\widetilde F=EF$ and $\widetilde f=Ef$. The points $x'\in P$ for which $y=Ax'$ satisfies \Cref{eq:frac} are the solutions of
\[
 \widetilde F x'\le\widetilde f,\qquad
            J\widetilde A_i x'\ge Hk_i\widetilde A_i x\quad(i\in N),
\]
where $\widetilde A_i$ is the $i$th row of $\widetilde A$. By assumption, some solution satisfies one of the last $n$ inequalities strictly, say for agent $i$. We maximize $J\widetilde A_ix'$ over all solutions and consider an optimal vertex. Let $M\ge1$ be an upper bound on the absolute values of the entries of $\widetilde A$, $\widetilde F$ and $\widetilde f$. The coefficients of the system have absolute value at most $H2^LM$, and its right sides are multiples of $1/q$. By Cramer's rule, the difference between the two sides of the inequality for agent $i$ is a multiple of $1/(q\Delta)$ at this vertex, where $\Delta$ is the absolute value of a nonzero determinant and $\Delta\le D_0=l!(H2^LM)^l$. Since the difference is positive, it is at least $1/(qD_0)$. Dividing by $EJ\le EH2^L$, we obtain for $y=Ax'$ that
\[
 y_i-\frac{\alpha_i}{b^\top\alpha}z_i\ \ge\ \frac1{qD_0EH2^L},\qquad\text{and}\qquad
 y_{i'}\ge\frac{\alpha_{i'}}{b^\top\alpha}z_{i'}\quad(i'\in N).
\]
Let $b_{\min}=\min_ib_i$. We multiply the inequality for each agent $i'$ by $b_{i'}/z_{i'}$ and sum. Since $z_i\le1$, this gives $F_b(z)\ge1+b_{\min}/(qD_0EH2^L)$. Hence $C=\lceil D_0EH2^L/b_{\min}\rceil$ has the desired property.
\end{proof}

\begin{lemma}[Approximate equilibrium]\label{lem:approx}
Given a rational $0<\epsilon<1/4$, one can compute $x^0\in P$ in time polynomial in $\log(1/\epsilon)$ and the input length such that $z^0=Ax^0$ satisfies $z^0_i\ge b_i/2$ for all $i\in N$ and $F_b(z^0)\le1+\epsilon$.
\end{lemma}
\begin{proof}
Let $U=\{u\in\R_{\ge0}^n:u\le Ax\text{ for some }x\in P\}$. By the scaling of $A$, the set $U$ is contained in the unit cube and contains the unit simplex $\{u\ge0:\sum_iu_i\le1\}$. We compute $u\in U$ with $u_i\ge b_i/2$ for all $i$ and $F_b(u)\le1+\epsilon$ by the ellipsoid method~\citep{GLS88}. A linear program then gives $x^0\in P$ with $Ax^0\ge u$, which has the desired properties because $F_b$ is nonincreasing in every coordinate.

The set of all such $u$ is convex, since $F_b$ is a maximum of convex functions. For the ellipsoid method, we need to separate a given point from this set and to show that the set contains a ball that is not too small. Points outside $U$ can be separated by linear programming duality. If $u>0$ violates $F_b(u)\le1+\epsilon$, let $y$ attain the maximum in the definition of $F_b(u)$. The gradient of the convex function $\sum_ib_iy_i/u_i$ at $u$ gives a separating hyperplane. All these computations take polynomial time in the input length and the bit length of $u$.

For the ball, let $u^*$ maximize $\sum_ib_i\log u_i$ over $U$. By the first-order condition, $F_b(u^*)=1$. Applying this to a point $y\in Z$ with $y_i=1$ gives $u^*_i\ge b_i$. Let $\theta=\epsilon/(1+\epsilon)$. Every $u\in(1-\theta)u^*+\theta U$ is in $U$ and satisfies $u\ge(1-\theta)u^*$. Hence $u_i\ge b_i/2$ and $F_b(u)\le1/(1-\theta)=1+\epsilon$. Since the unit simplex contains the ball of radius $1/(4n)$ around the point with all coordinates $1/(2n)$, the set $(1-\theta)u^*+\theta U$ contains a ball of radius $\theta/(4n)$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:poly}]
Let $C$ be the integer from \Cref{lem:gap}, $M$ the bound in its proof, $D_1=(l!M^l)^{l+1}$ and $s_0=l+1$. Let
\[
 \eta=\frac{b_{\min}^2}{64s_0CD_1},\qquad Q=\big\lceil2^{s_0(s_0+1)}\eta^{-s_0}\big\rceil,\qquad \epsilon=\frac1{8CD_1Q}.
\]
These numbers have polynomial bit length. Let $x^0$ and $z^0$ be as in \Cref{lem:approx} for this $\epsilon$. By the constructive version of Carath\'eodory's theorem~\citep{GLS88}, we can write $x^0=\sum_{j=1}^s\lambda_jx^j$ with $s\le s_0$, vertices $x^j$ of $P$, and coefficients $\lambda_j>0$ that sum to one. The vertices have a common denominator of at most $D_1$, since each of them has a denominator of at most $l!M^l$. This bound does not depend on $x^0$, so we could use it in the definition of $\epsilon$.

Using simultaneous Diophantine approximation~\citep{LLL82}, as \citet{PG} do for the core, we can compute integers $1\le k\le Q$ and $p_1,\ldots,p_s$ with $|k\lambda_j-p_j|\le\eta$ for all $j$. Since $\eta<1$ and $k\lambda_j>0$, we have $p_j\ge0$. Since $s_0\eta<1$, we have $\sum_jp_j=k$. We return $x=\sum_j\frac{p_j}kx^j\in P$, and let $z=Ax$.

Each coordinate of $Ax^j$ is in $[0,1]$, so $|z_i-z_i^0|\le s_0\eta/k$ for all $i$, and hence $z_i\ge b_{\min}/4$. For every $y\in Z$,
\[
 \sum_{i\in N}b_iy_i\Big|\frac1{z_i}-\frac1{z^0_i}\Big|
 \ \le\ \max_{i\in N}\frac{|z_i-z^0_i|}{z_iz^0_i}
 \ \le\ \frac{8s_0\eta}{k\,b_{\min}^2}=\frac1{8CD_1k}.
\]
Since $k\le Q$, we also have $\epsilon\le1/(8CD_1k)$. Therefore,
\[
 F_b(z)\ \le\ 1+\epsilon+\frac1{8CD_1k}\ <\ 1+\frac1{CD_1k}.
\]
For some positive integer $q\le D_1k$, the vector $qx$ is integral. By \Cref{lem:gap}, a violation of the proposition would imply $F_b(z)\ge1+1/(Cq)\ge1+1/(CD_1k)$, which is a contradiction.
\end{proof}

\subsection{A Strongly Polynomial-Time Algorithm}\label{app:sp}
We return to the model of public goods in \Cref{sec:settings}. The strongly polynomial-time algorithm of \citet{PG} computes an allocation for which no $y\in Z$ satisfies \Cref{eq:frac} with at least one strict inequality for any nonzero $\alpha\in\{0,1\}^n$. This is slightly stronger than the core, which requires a strict inequality for some $i$ with $\alpha_i=1$. We extend this guarantee to vectors on a finer grid.

\begin{lemma}[Grid]\label{lem:grid}
For divisible public goods with arbitrary rational shares and a positive integer $K$, one can compute a rational allocation with profile $z>0$ such that no $y\in Z$ and no nonzero $\alpha\in\{0,1/K,\ldots,1\}^n$ satisfy \Cref{eq:frac} with at least one strict inequality. The algorithm uses a number of arithmetic operations and comparisons polynomial in $n$, $m$ and $\log(2K)$, on numbers of bit length polynomial in the input length, including the encoding of $K$.
\end{lemma}

For equal entitlements, we take $K=n$, which proves the second part of \Cref{thm:good}. For arbitrary entitlements, we can take $K=H$, but the number of operations then depends on the encoding length of the shares.

\begin{proof}
We adapt the strongly polynomial algorithm of \citet{PG} for the core of public goods. We describe its invariants and the changes to each step that uses the family of tests $\alpha$. All other steps are unchanged.

\emph{Invariants.} We use their notation with $\beta=b$ and scale the values of each agent such that the maximum is one. The algorithm processes the agents in blocks. For the set $I$ of agents in the current prefix of blocks, let $A_I$ be the matrix of values and
\[
 {\cal P}_I=\{p\in\R_{\ge0}^I:A_I^\top p\le\one\},\qquad
 C_I(u)=\max_{p\in{\cal P}_I}p^\top u .
\]
A \emph{test} is the restriction to $I$ of a vector in $\{0,1/K,\ldots,1\}^n$, where we allow the zero vector. A state consists of demands $u\in\R_{>0}^I$, weights $w\in{\cal P}_I$ with $w>0$, and a subspace $\mathcal L\subseteq\R^I$ containing $\one$. We write $d=w\odot u$ and $D=\diag(d)$, where $\odot$ denotes the coordinatewise product. As in the original algorithm, we maintain that every test $\chi\notin\mathcal L$ has a \emph{witness}, that is,
\begin{equation}\label{eq:wgs}
                  \chi^\top(p\odot u-b_I)>0\qquad\text{for some }p\in{\cal P}_I .
\end{equation}
At termination, we require that $C_N(u)=w^\top u$ and $d-b\in\mathcal L^\perp$. Initially, $\mathcal L$ is the full space. The algorithm repeatedly intersects $\mathcal L$ with a hyperplane and shortens the resulting space, and it maintains witnesses for all tests that leave $\mathcal L$. When a new block is added, $\mathcal L$ is extended by a free coordinate for each of its agents. Then a test is in the new space if and only if its restriction is in the old one.

\emph{Precision.} We replace the size parameter $\hat n$ in all precision constants by
\[
               N_*=10\big(n+m+\lceil\log_2(2K)\rceil+2\big)^2,
\]
and define $\Lambda=2^{(1000N_*)^8}$ and the other constants from this parameter. The instance itself does not change. All bounds on the numbers of iterations and on the precision that are polynomial in $\hat n$ become polynomial in $n$, $m$ and $\log(2K)$.

\emph{Shortening the space.} After intersecting $\mathcal L$ with a hyperplane, we compute a reduced basis of the lattice of integral points in the intersection. We retain the initial basis vectors up to and including the last one whose Gram--Schmidt vector has length at most $K\sqrt n$. No test is lost. For a test $\chi$ in the intersection, $K\chi$ is a lattice vector of length at most $K\sqrt n$. If its last nonzero coefficient in the basis belonged to a discarded vector, its projection orthogonal to all earlier basis vectors would be longer than $K\sqrt n$. In particular, $\one$ remains in the space. Free coordinates can be treated separately, since all restrictions of tests are on the same grid. As before, the dimension decreases at most $n$ times.

By the properties of reduced bases~\citep{LLL82}, each retained vector has squared length at most $2^{n-1}nK^2$, so its entries are at most $2^{2n}nK$. For a basis matrix $U$, the projection onto $D\mathcal L$ along $\mathcal L^\perp$ is
\[
             \Pi_D=DU(U^\top DU)^{-1}U^\top .
\]
By a result of \citet{BTT90}, its transpose is a convex combination of interpolation maps for nonsingular square submatrices of $U$ formed by rows. The determinants of these submatrices are nonzero integers. Bounding the cofactors gives a bound of $n^3n!(2^{2n}nK)^n\le2^{8N_*^2}<\Lambda^{1/100}$ on the norms, as required.

\emph{Choosing a hyperplane.} For a nonzero signal $\omega\in D\mathcal L$ with $|\one^\top\omega|\le\Lambda^{-1}\norm\omega$, the hyperplane construction of \citet{PG} gives an integral vector $\zeta$ and an integer $1\le\tau\le2^{100N_*^5}$ with
\[
 \norm{\tau\omega/\norm\omega-\zeta}<2^{-20N_*^3}.
\]
The bound on $|\one^\top\omega|$ implies $\one^\top\zeta=0$, since $\one^\top\zeta$ is an integer. If $\zeta$ were in $\mathcal L^\perp$, applying $\Pi_D$ to the difference would contradict $\tau\ge1$ by the bound on its norm. If $\zeta^\top\chi\ne0$ for a test $\chi$, then $|\zeta^\top\chi|\ge1/K$, and therefore
\[
  \frac{|\omega^\top\chi|}{\norm\omega}
  \ge\frac{1/K-n2^{-20N_*^3}}{\tau}>\Lambda^{-1}.
\]
Thus every test excluded by the hyperplane has the required margin. This includes hyperplanes that involve only the large coordinates, since the restriction of a test to these coordinates is on the grid.

\emph{Witnesses and reserves.} The estimates for the corrections concern $u$, $w$, $\mathcal L$ and the bound on the projection, and do not depend on the family of tests. The proof uses tests in the following places, and in each of them only that $0\le\chi_i\le1$.
\begin{itemize}
\item For a test $\chi\in\mathcal L$, we have $\chi^\top\Pi_Da=\chi^\top a$ for every vector $a$. For an error vector $\xi$, we have $|\chi^\top\xi|\le n\norm\xi$. Hence the two opposite signals at a hyperplane still provide a witness for each test that leaves the space, with the same margins as in the original algorithm.
\item In the correction for oversized coordinates, a witness is first found for the restriction of a test to the coordinates outside a set $J$. Its margin for the full test is smaller by at most $\sum_{i\in J}b_i$, since each coordinate $i\in J$ contributes $\chi_i(p_iu_i-b_i)\ge-b_i$. The same bound applies when a block of agents is added with weight zero in the witness.
\item When the demands change by $\Delta u$, the margin changes by $|\chi^\top(p\odot\Delta u)|\le\sum_ip_i|\Delta u_i|$, which is at most $4n\norm{w\odot\Delta u}$ if $p_i\le4w_i$ for all $i$. A reserve that is expressed by lowering the demands coordinatewise is monotone for every nonnegative test. These are the estimates used in the reserve analysis of \citet{PG}.
\item If a convex combination of vertices of ${\cal P}_I$ is a witness with some margin, so is one of the vertices, since the margin is linear in $p$. The decomposition of witnesses and the padding with zeros are therefore unchanged.
\end{itemize}

\emph{Replacing numbers by shorter ones.} The algorithm replaces the current numbers by numbers of bounded bit length that preserve the relevant signs, using the sign preservation lemma of \citet{PG}. For the stored witnesses, we apply this lemma with the norm bound $(n+1)K$ instead of $n+1$. Indeed, $\chi^\top a-\theta\ge0$ has the same sign as the integral linear form with coefficients $(K\chi,K)$ at $(a,-\theta)$, whose $\ell_1$ norm is at most $(n+1)K$. This applies to the fixed scalar deduction in the first replacement and to the variable deductions in the later ones. Taking the closures of the resulting regions preserves nonstrict inequalities, which is what the algorithm requires at the reduced demands with reserve. The number of inequalities and their bit lengths before substitution are polynomial in $n$ and $\log(2K)$. The choices of the reference, the pivot and the rounding intervals do not involve tests, so their bounds hold for the new parameter. The algorithm never lists the tests.

\emph{Termination.} With these bounds, the progress and iteration bounds of \citet{PG} apply. At termination, $\one\in\mathcal L$ and $d-b\in\mathcal L^\perp$ give $C_N(u)=w^\top u=\one^\top b=1$. By linear programming duality, some allocation of the budget has a profile of at least $u$. Since $w>0$ and $w^\top y\le1=w^\top u$ for every $y\in Z$, this profile is exactly $u$. Let $\chi$ be a nonzero test and let $y\in Z$. If $\chi\notin\mathcal L$, let $p$ be its witness. Multiplying the inequalities in \Cref{eq:frac} for $\alpha=\chi$ and $z=u$ by $p_i$ and summing would give $b^\top\chi\ge(b^\top\chi)\,p^\top y\ge\chi^\top(p\odot u)$, which contradicts \Cref{eq:wgs}. If $\chi\in\mathcal L$, then $\chi^\top(w\odot u)=b^\top\chi$. Multiplying the inequalities by $w_i>0$ and summing, with a strict inequality for some $i$, would give $b^\top\chi\ge(b^\top\chi)\,w^\top y>\chi^\top(w\odot u)=b^\top\chi$, which is a contradiction.
\end{proof}

\section{Hardness of Verification}\label{app:checks}
This appendix proves \Cref{thm:verify}.

\paragraph{Membership in coNP.}
In each case, a violation is certified by the two coalitions. Given the coalitions, a linear program maximizes the sum of the improvements over all deviations that satisfy the weak inequalities, where the sum is over the agents whose strict improvement counts. The coalitions are a violation if and only if this program is feasible and its maximum is positive.

\paragraph{Reductions.}
Both reductions are from perfect three-dimensional matching~\citep{Karp72}. An instance consists of three disjoint sets of $k\ge1$ elements each and a list of triples that contain one element of each set. The question is whether some $k$ of the triples cover all $3k$ elements. We may assume that every element is contained in some triple and that there are at least $k$ triples, since otherwise the answer is no.

The use of this problem for verifying fairness started with the reductions of \citet{MMT25,MMT26} for the weak core. Our first reduction builds on that of \citet{DC} for the core of private chores. It also has one agent for each triple, costs in $\{1,2\}$, and agents whose costs differ by one, but the given allocation is always in the core, and it violates GF exactly if there is a perfect matching. Our second reduction is similar to that of \citet{PB} for the zero-externality core, but has an additional agent who gives up her claim.

\subsection{Group Fairness for Private Chores}
\paragraph{Construction.}
There is an agent for each triple and an additional agent $R$. Let $n$ be the number of agents, so $n\ge k+1$, and let
\[
                c=2n,\qquad G=3c(k+1),\qquad E=3c-1.
\]
There are the following chores, and all costs not listed are two.
\begin{itemize}
\item For each triple agent, there are $G$ \emph{exclusive} chores, which cost one for her.
\item For agent $R$, there are $E$ exclusive chores, which cost one for $R$.
\item For each of the $3k$ elements, there are $c$ \emph{element chores}, which cost one for $R$ and for the agents whose triples contain the element.
\end{itemize}
In the given allocation, each triple agent performs her exclusive chores, and $R$ performs her exclusive chores and all element chores.

\paragraph{Properties of the allocation.}
The allocation is integral. It has minimum total cost, and hence is PO, since every chore is performed at cost one. Each triple agent has cost $G$, and $R$ has cost $E+3kc=G-1$. For a triple agent, the bundle of $R$ costs $2(G-1)-3c$, which is larger than $G$ because $G\ge6c$. Every other bundle costs $2G$ for any agent who does not own it. Hence the allocation is strictly envy-free.

\paragraph{Violations of GF give a matching.}
Suppose that $S,T$ violate GF, and let $s=|S|$ and $\lambda=|S|/|T|$. By scaling, the members of $S$ can divide $\lambda$ units of every chore of $T$ such that each of them has at most her current cost and one of them has less. We call this the new division. The chores to be divided have a total amount of $sG-\lambda\,\mathbf1_{\{R\in T\}}$, and the current costs of $S$ sum to $sG-\mathbf1_{\{R\in S\}}$. Let $e$ be the amount that is performed at cost two in the new division. Its total cost is the total amount plus $e$, so
\begin{equation}\label{eq:gfe}
            0\le e<\lambda\,\mathbf1_{\{R\in T\}}-\mathbf1_{\{R\in S\}}.
\end{equation}

\emph{We have $R\in S\cap T$ and $\lambda>1$.} \Cref{eq:gfe} implies $R\in T$. If $R\notin S$, the $\lambda E$ units of the exclusive chores of $R$ are performed at cost two, so $e\ge\lambda E\ge\lambda$, a contradiction. Hence $R\in S$, and $\lambda>1$ by \Cref{eq:gfe}. In particular, $T\ne N$, which shows that the given allocation is in the core.

\emph{We have $T=\{R\}$.} Suppose that $T$ contains a triple agent. In the new division, she performs at most $G$ of the $\lambda G$ units of her exclusive chores, and only if she is in $S$. The other units are performed at cost two, so $e\ge(\lambda-1)G$, which contradicts \Cref{eq:gfe}. Hence $T=\{R\}$, $\lambda=s\ge2$ and $e<s-1$.

\emph{We have $s\le k+1$.} Agent $R$ performs at most $G-1$ of the $sE$ units of her exclusive chores. The rest is performed at cost two, so $sE-(G-1)\le e<s-1$ and hence $s(E-1)<G-2$. For $s\ge k+2$, however,
\[
 s(E-1)\ge(k+2)(3c-2)=G+3c-2(k+2)\ge G-2,
\]
since $c=2n\ge2k+2$.

\emph{We have $s\ge k+1$.} Since $s\ge2$, the coalition $S$ contains a triple agent. In the new division, a total of $s(G-1)$ units is performed. The members of $S$ other than her have current costs that sum to $(s-1)G-1$, so they perform at most this many units. She therefore performs at least $G-(s-1)$ units. At most $3cs$ of them are at cost one, namely her element chores, and fewer than $s-1$ are at cost two. If $s\le k$, then $3cs\le G-3c$, so she performs fewer than $G-3c+(s-1)<G-(s-1)$ units, a contradiction.

\emph{The $k$ triple agents in $S$ form a perfect matching.} By the above, $S$ consists of $R$ and $k$ triple agents. If their triples do not cover some element, only $R$ can perform the corresponding element chores and her exclusive chores at cost one. These are $s(E+c)$ units, of which $R$ performs at most $G-1$. Hence $s(E+c)-(G-1)\le e<s-1$. However, $s(E+c)=(k+1)(4c-1)=G+(k+1)(c-1)\ge G+(s-1)$, a contradiction. Thus the $k$ triples cover all $3k$ elements.

\paragraph{Matchings give a violation of GF.}
Let $S$ consist of $R$ and the $k$ agents of a perfect matching, and let $T=\{R\}$, so that $\lambda=k+1$. We give each triple agent $k+1$ units of each of the $3c$ element chores for her elements, which cost $3c(k+1)=G$. We give $R$ all $(k+1)E=G-(k+1)<G-1$ units of her exclusive chores. This violates GF. The number of chores is polynomial and all costs are in $\{1,2\}$, so verifying GF is strongly coNP-hard.

\subsection{Group Harm Ratio for Public Resources}
\paragraph{Construction.}
By repeating a triple if necessary, we may assume that the list has $\mu>k$ triples. There are two special agents $d$ and $a$, an agent for each element, and a \emph{label agent} $L_j$ for each triple $j$. Let
\[
       n=2+3k+\mu,\qquad K=4k+1,\qquad \epsilon=\frac1{100n^4}.
\]
Then $K<n$. For each triple $j$, let
\[
 v^j=\frac1K e_a+\frac{k}{K}\Big(e_{L_j}+\sum_{u\in j}e_u\Big),
\]
whose entries sum to one. Let $\sigma=1$ for goods and $\sigma=-1$ for bads. There are the following alternatives.
\begin{itemize}
\item The \emph{base alternative} is $\one$. The given allocation consists only of this alternative.
\item For each triple $j$, the \emph{triple alternative} is $\one-e_d+(1+\sigma\epsilon)v^j$.
\item For bads, there is also an axis $4n\,e_i$ for each agent $i$.
\end{itemize}
Multiplying all entries by a common factor makes them integers that are polynomially bounded, so the reductions show strong hardness.

\paragraph{The given allocation is PO.}
For goods, every other allocation gives agent $d$ a utility below one. For bads, we use the weights $1/2$ for agent $d$ and one for all other agents. The base alternative has weighted cost $n-1/2$, each triple alternative has weighted cost $n-\epsilon$, and each axis has weighted cost at least $2n$. Hence the base alternative is the unique minimizer.

\paragraph{Matchings give a violation of 1-EGHR.}
Consider the uniform distribution over the $k$ triple alternatives of a perfect matching. The average of the vectors $v^j$ is $1/K$ for the members of the set $S$ of agent $a$, the $3k$ element agents and the $k$ label agents of the matching, and zero for all other agents. We have $|S|=K$. Let $D=\{d\}$, so that $r=1+1/K$. Each member of $S$ obtains $1+(1+\sigma\epsilon)/K$, which is strictly better than $r$. Agent $d$ obtains zero, and all bystanders obtain one. This violates 1-EGHR and hence 1-GHR.

\paragraph{Violations of 1-GHR give a matching.}
Suppose that $S$, $D$ and $y\in Z$ violate 1-GHR. Let $q$ be the vector of bounds in \Cref{def:ghr}, that is, $q_i=1+|D|/|S|$ for $i\in S$, $q_i=0$ for $i\in D$, and $q_i=1$ otherwise. Then $\sum_iq_i=n$, and $D\neq\varnothing$ since the given allocation is PO. Let $p$ be the total probability of the triple alternatives in the allocation with profile $y$, and let $t$ be that of the axes, where $t=0$ for goods.

\emph{The profile $y$ is close to $q$.} The entries of the base alternative, a triple alternative and an axis sum to $n$, $n+\sigma\epsilon$ and $4n$, respectively. For goods, $y\ge q$, and for bads, $y\le q$. In both cases, summing the differences gives
\[
               0<\|y-q\|_1=\epsilon p-3nt .
\]
Hence $p>0$ and $3nt<\epsilon p$. Let $v$ be the average of the vectors $v^j$ under the probabilities of the triple alternatives conditioned on choosing one of them. Since each axis has $\ell_1$ distance at most $5n$ from $\one$,
\[
 \big\|(q-\one)-p(v-e_d)\big\|_1\ \le\ \|y-q\|_1+\epsilon p+5nt\ =\ 2\epsilon p+2nt\ <\ 4\epsilon p .
\]

\emph{We have $D=\{d\}$, and $v$ is close to uniform on $S$.} For $i\in D$ with $i\ne d$, the corresponding entry of $(q-\one)-p(v-e_d)$ is $-1-pv_i\le-1$, which contradicts the bound. Hence $D=\{d\}$. The entry for $d$ gives $|1-p|<4\epsilon p$. Let $u_S=\one_S/|S|$. The other entries give $\|u_S-pv\|_1<4\epsilon p$, and by the triangle inequality, $\|v-u_S\|_1<8\epsilon$.

\emph{We have $|S|=K$.} Since $v_a=1/K>8\epsilon$, agent $a$ is in $S$, and $|1/|S|-1/K|<8\epsilon$. Since $|S|$ and $K$ are at most $n$, distinct values would differ by at least $1/n^2$ in their reciprocals. Hence $|S|=K$.

\emph{Exactly $k$ label agents are in $S$.} Let $\pi_j$ be the conditional probability of triple $j$. Since $v_{L_j}=\pi_jk/K$, we have
\[
       \Big|\pi_j-\frac{\mathbf1_{\{L_j\in S\}}}{k}\Big|
                          <\frac{8\epsilon K}{k} .
\]
Summing over all $\mu$ triples, the number of label agents in $S$ differs from $k$ by less than $8\mu\epsilon K<1$.

\emph{The $k$ selected triples are disjoint.} For a triple $j$ with $L_j\in S$, we have $\pi_jk/K>1/K-8\epsilon$. If two such triples shared an element $u$, then $v_u>2/K-16\epsilon$. However, $v_u\le1/K+8\epsilon$ since $v$ is close to $u_S$, and $24\epsilon<1/K$, a contradiction. Hence the $k$ selected triples form a perfect matching.

\paragraph{The given allocation is in the core.}
A coalition $S$ that blocks in the core for goods or in the zero-externality core for bads gives a violation of 1-GHR with $D=N\setminus S$. We have shown that $|D|=1$ and $|S|=K$, so $n=K+1=4k+2$. This contradicts $n=2+3k+\mu$ and $\mu>k$.

\section{Welfare Guarantee of the Group Harm Ratio}\label{app:welfare}
\citet{EFS} bound the loss in Nash welfare under 1-GHR for public goods with equal entitlements, and ask about arbitrary entitlements. We determine the best possible factor for every vector $b$ of shares. The \emph{weighted Nash welfare} of a profile $z$ is $G_b(z)=\prod_{i\in N} z_i^{b_i}$. For a nonempty proper subset $H\subset N$, order the agents in $N\setminus H$ by nondecreasing shares, and let $\beta_j$ be the sum of the shares of agent $j\in N\setminus H$ and all agents before her in this order. For $n\ge2$, let
\[
 C(b)=\max_{\varnothing\ne H\subsetneq N}\ \prod_{j\in N\setminus H}\left(1+\frac{b(H)}{\beta_j}\right)^{b_j},
\]
and let $C(b)=1$ for $n=1$.

\begin{proposition}\label{prop:welfare}
Consider public goods with shares $b$. If an allocation with profile $z>0$ satisfies 1-GHR, then $G_b(y)\le C(b)\,G_b(z)$ for every $y\in Z$. The factor $C(b)$ cannot be improved, even for instances with two projects. We have $C(b)\le2$, and $C(b)=\binom{n}{\lfloor n/2\rfloor}^{1/n}$ for equal entitlements.
\end{proposition}
\begin{proof}
\emph{Upper bound.} Let $y\in Z$. We may assume that $y>0$, since otherwise $G_b(y)=0$. Let $\rho_i=y_i/z_i$ and $H=\{i\in N:\rho_i<1\}$. If $H=\varnothing$, then $y=z$ since $z$ is PO, and if $H=N$, then $G_b(y)<G_b(z)$. Otherwise, order the agents in $N\setminus H$ by nonincreasing $\rho_i$. Let $S_j$ consist of agent $j$ and all agents before her in this order. Then
\begin{equation}\label{eq:rho}
 \rho_j\le1+\frac{b(H)}{b(S_j)}\qquad(j\in N\setminus H).
\end{equation}
Otherwise, all members of $S_j$ would have a ratio strictly larger than the right side. Since agents outside $S_j\cup H$ have a ratio of at least one, this would violate 1-GHR for $S=S_j$ and $D=H$. Hence
\[
 \log\frac{G_b(y)}{G_b(z)}\ \le\ \sum_{j\in N\setminus H}b_j\log\rho_j\ \le\ \sum_{j\in N\setminus H}b_jf\big(b(S_j)\big),\qquad\text{where }f(t)=\log\Big(1+\frac{b(H)}t\Big).
\]

\emph{The worst order.} We show that the right side is maximized if the agents are ordered by nondecreasing shares, in which case it is at most $\log C(b)$. Consider two adjacent agents with shares $\beta\le\beta'$, and let $\tau$ be the sum of the shares of all agents before them. Let $\tau'=\tau+\beta+\beta'$. Placing the agent with share $\beta$ first instead of second changes the sum by
\[
 \beta\big(f(\tau+\beta)-f(\tau')\big)-\beta'\big(f(\tau+\beta')-f(\tau')\big)
 =\beta\beta'\left(\frac1{\beta'}\int_{\tau+\beta}^{\tau'}-f'(t)\,dt-\frac1{\beta}\int_{\tau+\beta'}^{\tau'}-f'(t)\,dt\right)\ge0 .
\]
The inequality holds because $-f'$ is decreasing, and the first average is over a longer interval with the same right endpoint. Repeatedly exchanging adjacent agents gives the claim.

\emph{Bound of two and equal entitlements.} Let $h=b(H)$. For any order, the sum $\sum_jb_jf(b(S_j))$ is a right Riemann sum of the decreasing function $f$ on $(0,1-h]$, so it is at most the improper integral
\[
 \int_0^{1-h}\log\Big(1+\frac ht\Big)dt=-h\log h-(1-h)\log(1-h)\le\log2 .
\]
For equal entitlements and $|H|=k$, the $n$th power of the product in the definition of $C(b)$ is $\prod_{j=1}^{n-k}(1+k/j)=\binom nk$, which is maximized for $k=\lfloor n/2\rfloor$.

\emph{Tightness.} For $n=1$, there is nothing to prove. Otherwise, let $H$ attain the maximum in the definition of $C(b)$ and let $0<\epsilon<1$. Consider two projects. The first has utility one for every agent. The second has utility $1-\epsilon$ for the agents in $H$ and $1+b(H)/\beta_j-\epsilon$ for each $j\in N\setminus H$. Choose $\epsilon$ small enough that these are all larger than one for $j\in N\setminus H$. We claim that funding only the first project satisfies 1-GHR. Suppose that $S$, $D$ and $y$ violate it. Then $y$ gives positive weight to the second project, so $y_i<1$ for all $i\in H$, and hence $H\subseteq D$. Let $j$ be the last member of $S\subseteq N\setminus H$ in the order by nondecreasing shares. Then $b(S)\le\beta_j$, so $r\ge1+b(H)/\beta_j>y_j$, a contradiction. The weighted Nash welfare of the second project tends to $C(b)$ as $\epsilon$ tends to zero, whereas that of the first is one. Choosing $\epsilon$ rational gives rational instances.
\end{proof}

\section{Group Envy-Freeness up to One Chore}\label{app:overlap}
This appendix extends \Cref{prop:int} to the setting in which the chore that an agent removes from her own bundle is also removed from the bundle that she receives, as in the definition of GEF1 of \citet{AR}. Consider an integral allocation $A$ of chores that is supported by $\lambda\in\R_{>0}^n$ and satisfies \Cref{eq:interval}. In this appendix, we write prices as nonnegative numbers $p_g=\min_{i\in N}\lambda_ic_{ig}$. For each agent $i$ with a chore of positive price, let $g_i\in A_i$ be a chore of maximum price, and let $\delta_i=p_{g_i}$. For the other agents, there is no chore $g_i$ and $\delta_i=0$. \Cref{eq:interval} then states that, for some $h\ge0$,
\begin{equation}\label{eq:chorebounds}
                         p(A_i)-\delta_i\ \le\ hb_i\ \le\ p(A_i)\qquad(i\in N).
\end{equation}

\begin{proposition}\label{prop:overlap}
Let $S,T\subseteq N$ be nonempty, let $r=b(T)/b(S)$, and let $(Y_i)_{i\in S}$ be a division of the chores in $\bigcup_{j\in T}A_j$ among the members of $S$, with each chore assigned to one agent. There are sets $O_i\subseteq A_i$ with $|O_i|\le1$ for $i\in S$ such that the costs $c_i(Y_i\setminus O_i)$ are not a Pareto improvement on the benchmarks $r\,c_i(A_i\setminus O_i)$. In particular, $A$ satisfies GEF1 for equal entitlements.
\end{proposition}
\begin{proof}
Let $R$ be the set of agents $i\in S$ for which $g_i$ exists and is in $Y_i$. Since $Y_i$ contains only chores of $T$, we have $R\subseteq S\cap T$. For $i\in S\setminus R$, let $O_i=\{g_i\}$ if $g_i$ exists, and $O_i=\varnothing$ otherwise. For $i\in R$, let $O_i=\{g_i\}$ if $r\ge1$, and $O_i=\varnothing$ if $r<1$.

Suppose that the costs $c_i(Y_i\setminus O_i)$ are a Pareto improvement. We have $p(X)\le\lambda_ic_i(X)$ for every set $X$ of chores, with equality if $X\subseteq A_i$. Multiplying the inequality for agent $i$ by $\lambda_i$ therefore gives $p(Y_i\setminus O_i)\le r\,p(A_i\setminus O_i)$, with a strict inequality for some $i\in S$. Together with \Cref{eq:chorebounds}, we obtain the following bounds.
\begin{itemize}
\item For $i\in S\setminus R$, we have $p(Y_i)=p(Y_i\setminus O_i)\le r\big(p(A_i)-\delta_i\big)\le r\,hb_i$.
\item For $i\in R$ and $r\ge1$, we have $p(Y_i)\le r\big(p(A_i)-\delta_i\big)+\delta_i=p(A_i)+(r-1)\big(p(A_i)-\delta_i\big)\le p(A_i)+(r-1)hb_i$.
\item For $i\in R$ and $r<1$, we have $p(Y_i)\le r\,p(A_i)=p(A_i)-(1-r)p(A_i)\le p(A_i)+(r-1)hb_i$.
\end{itemize}
The first inequality in one of these bounds is strict. Summing over all $i\in S$ and using $r\,b(S)=b(T)$, we get
\[
       \sum_{j\in T}p(A_j)=\sum_{i\in S}p(Y_i)\ <\ \sum_{i\in R}p(A_i)+h\big(b(T)-b(R)\big)\ \le\ \sum_{j\in T}p(A_j),
\]
where the last inequality uses $R\subseteq T$ and $hb_j\le p(A_j)$ for $j\in T\setminus R$. This is a contradiction. For equal entitlements and $|S|=|T|$, the statement is the definition of GEF1.
\end{proof}

\section{Variants and Boundary Cases}\label{app:variants}
\subsection{Groups of Equal Entitlement}\label{app:mass}
For arbitrary entitlements, one can also restrict GF to coalitions with $b(S)=b(T)$ instead of $|S|=|T|$. If no two agents have the same entitlement, this criterion need not compare individual agents at all. It is nevertheless as hard to achieve as GEF.

\begin{proposition}\label{prop:mass}
Under polynomial-time search reductions, computing an allocation of private chores with positive costs and arbitrary entitlements that satisfies GF for all $S,T$ with $b(S)=b(T)$ is CLS-complete.
\end{proposition}
\begin{proof}
\emph{Membership.} By \Cref{prop:impl}, an equilibrium allocation has this property.

\emph{Construction.} We reduce from computing an EF and PO allocation for the instances used by \citet{DC} to prove hardness for EF and PO with unequal entitlements, where agent $i$ has the entitlement $B_i=2^{k_i}$ for an integer $k_i\ge0$ after scaling. Let $L=1+\max_ik_i$. As in their reduction for the core with unequal entitlements, we replace every agent $i$ by several copies with the same costs, which are divided into two \emph{chains}. The entitlements of the copies in each chain are the fractions $1/2,1/4,\ldots,2^{-L},2^{-L}$ of $B_i/2$. The number of copies is polynomial in the input length. Given an allocation of the new instance with the property in the proposition, let $X_i$ be the sum of the bundles of all copies of agent $i$, and let $z_i=c_i(X_i)$. We show that $(X_i)_{i\in N}$ is EF and PO.

\emph{The cost of each copy of an agent is proportional to her entitlement.} Two sets of copies of the same agent with equal total entitlement have equal total cost. Otherwise, the set with the higher total cost could divide the chores of the other set in proportion to its members' current costs, which would be a Pareto improvement. In particular, the two chains of an agent have equal cost. Within a chain, each copy except the last has the same entitlement, and hence the same cost, as all later copies together. The claim follows by induction.

\emph{PO.} For $S=T$ equal to the set of all copies, the property states that the allocation of the new instance is PO. A Pareto improvement on $(z_i)_{i\in N}$ in the original instance could be divided among the copies in proportion to their entitlements and would be a Pareto improvement in the new instance.

\emph{EF.} Suppose that $c_i(X_j)/B_j<z_i/B_i$ for two agents $i,j$. Let $S$ contain copies of each agent $l$ whose entitlements sum to $t_lB_l$, where
\[
       t_i=\frac12+\frac1{2B_i},\qquad
       t_j=\frac12-\frac1{2B_j},\qquad
       t_l=\frac12\quad (l\ne i,j).
\]
Such copies exist. A $1/(2B_l)$ fraction of agent $l$ is a $2^{-k_l}$ fraction of one of her chains, which is the whole chain for $k_l=0$ and the entitlement of a single copy for $k_l\ge1$. We therefore take one chain and add these copies from the other chain for $i$, and remove them from the chain for $j$. Let $T$ contain one chain of every agent, where for agent $j$ we choose the chain whose bundle $Y$ has the lower cost for agent $i$, so that $c_i(Y)\le c_i(X_j)/2$. Both $S$ and $T$ have total entitlement $\frac12\sum_lB_l$.

We divide the chores of $T$ among $S$ as follows. Each agent's copies in $S$ receive the chores of her chain in $T$, except that a $1/B_j$ fraction of $Y$ is moved from the copies of $j$ to those of $i$. The copies of agent $l\ne i,j$ in $S$ then have total cost $z_l/2=t_lz_l$, and those of agent $j$ have total cost $(1-1/B_j)z_j/2=t_jz_j$. The copies of agent $i$ have total cost
\[
        \frac{z_i}2+\frac{c_i(Y)}{B_j}\ \le\ \frac{z_i}2+\frac{c_i(X_j)}{2B_j}\ <\ \frac{z_i}2+\frac{z_i}{2B_i}=t_i z_i .
\]
Dividing these chores among the copies of each agent in proportion to their entitlements gives a Pareto improvement, which is a contradiction.
\end{proof}

\subsection{Zero Values and Costs}\label{app:edges}
\paragraph{Chores.}
Suppose that some agent has zero cost for a chore. We can give the chore to such an agent and remove it from the instance. This does not change any agent's cost. If a coalition had a deviation that includes such chores, it could omit them, which only decreases the costs of its members. Hence GF, GEF, EF, the core, proportionality and PO hold in the original instance if they hold after the removal. The same argument applies to the core up to one item. If no chores remain, every agent has zero cost, and these criteria are satisfied. This does not apply to PF, which requires every agent to have a positive cost.

\paragraph{Goods.}
Goods without value for any agent can be assigned arbitrarily, since they do not affect any utility.

\paragraph{Agents without value for any good.}
\Cref{thm:round} assumes that every agent has a positive value for some good, and this assumption is needed. Consider three agents with equal entitlements and nine goods. The first two agents have value one for every good, and the third has value zero. In any integral allocation, one of the first two agents receives at most four goods, so her benchmark is at most five after adding a good. Together with the third agent, she is entitled to two thirds of every good, which has value six for her. The third agent has utility and benchmark zero in any case. Hence this coalition blocks.

\FloatBarrier
\bibliography{fair-division-overview}
\end{document}